\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amssymb,mathtools,booktabs,array,tikz,pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{calc,arrows.meta,decorations.pathreplacing}
\PassOptionsToPackage{hyphens}{url}\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Fibonacci transitions from lattice fronts in disk-stacking phyllotaxis},
  pdfauthor={Vamshi Jandhyala}}

\newtheorem{theorem}{Theorem}

\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\newtheorem{remark}[lemma]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Hyp}{\mathbb H}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\Real}{Re}
\DeclareMathOperator{\Imag}{Im}
\DeclareMathOperator{\arsinh}{arsinh}
\DeclareMathOperator{\artanh}{artanh}

\title[Fibonacci transitions from lattice fronts]{Fibonacci transitions from lattice fronts\\ in disk-stacking phyllotaxis: a finite guarantee\\ and its breakdown}
\author{Vamshi Jandhyala}
\address{London, United Kingdom}
\email{vamshi.jandhyala@gmail.com}
\subjclass[2020]{92C80, 37N25, 52C15, 51M10}
\keywords{Phyllotaxis, disk stacking, Fibonacci transitions, hyperbolic geometry, computer-assisted proof}
\date{Preprint v1, 13 December 2026; not peer reviewed}

\begin{document}
\raggedbottom
\begin{abstract}
In the disk-stacking model of phyllotaxis, each new disk sits at the lowest place on a cylinder where it
touches two earlier disks, and diameters decrease linearly with height at a rate $h$. Starting from the
regular $(1,2)$ lattice front, we prove that for every $N$ the first $N$ parastichy transitions are
monotone Fibonacci transitions once $0<h<10^{-8}/F_{N+4}$. This is the finite form of the monotone
golden-ratio scenario of Gol\'e, Dumais and Douady for these fronts. The proof rests on an exact change of coordinates: contact between two
shrinking disks is the same as hyperbolic distance $2\arsinh(h/(2s))$ in a half-plane, with
$s=\sqrt{1-h^2/4}$, an instance of the classical fact that Euclidean circles with radius proportional to
height are hyperbolic circles, so the stack becomes a packing of equal hyperbolic disks. At the three rates we test a
fixed rate does not give every $N$: with computer-assisted proofs at the bearing $9/20$, we show that from the lattice front the stack cannot complete $230$, $700$ or $1430$
consecutive monotone Fibonacci transitions at $h=2/25$, $1/20$ and $1/50$ respectively. The mechanism is a slow
desynchronisation: distant parts of the front drift apart in height until a triangle of one stage must
be placed below a triangle of the stage before. We also prove that at a fixed stage the spread of heights
divided by $h$ has several limit points as $h\to0$, so no first-order drift law exists, and we give
numerical evidence that the drift per stage is of order $h^2$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Sunflower heads, pine cones and many other plant structures show two families of spirals, and the
numbers of spirals in the two families are usually consecutive Fibonacci numbers. A classical
explanation starts from one geometric rule~\cite{Schwendener,DouadyCouder}: new organs appear one at
a time, each in the first available space next to the older ones. Mitchison~\cite{Mitchison} argued that
under slow expansion and approximate lattice regularity this rule produces Fibonacci transitions. In
the disk-stacking version studied by Gol\'e, Dumais and Douady~\cite{GDD} and Gol\'e and
Douady~\cite{GD}, organs are disks on a cylinder, each placed at the lowest position where it touches two
disks already there. If the diameter slowly shrinks as the stack rises, the spiral counts climb through
the pairs $(1,2)\to(3,2)\to(3,5)\to(8,5)\to\cdots$. The question this paper answers is how long that can
last when every transition is required to be \emph{monotone}, one triangle per up vector with no
pentagon~\cite[pp.~19--21]{GDD}.

Gol\'e, Dumais and Douady state two expectations. One is that for a given number of primordia the stack
follows the monotone golden-ratio scenario, or at least the golden-ratio scenario, as long as the initial
front is regular enough and the rate is small enough~\cite[p.~29]{GDD}. The other is a conjecture~\cite[p.~30]{GDD}: for given counts $(m,n)$ and $N$,
there is a non-empty open set of tolerances $(\eps_1,\eps_2,\eps_3)$ such that fronts with irregularity
below $\eps_1$, notch angles below $60^\circ+\eps_2$ and rate below $\eps_3$ make $N$ (weak) Fibonacci
transitions. Earlier work showed that the conjecture fails in that form for nearly hexagonal fronts
with word $D^mU^n$, $m,n\ge2$, $n/2<m<2n$, because irregularity and rate interact~\cite{JandhyalaV3}. Here the
starting front is the exactly regular $(1,2)$ lattice front, whose notch angles lie between $66^\circ$ and
$106^\circ$, so they lie outside the conjecture's window whenever $\eps_2\le6^\circ$. Our results concern the first expectation for these
fronts, and the answer has two halves.

\subsection*{An example} Take the regular front of three disks with up vectors at bearing
$\beta=0.45$ radians and let the diameter fall by $0.05$ per unit of height. A direct simulation
places $40$ million disks. Every placement it makes is a rhombus or a triangle, and the parastichy numbers pass
cleanly through $27$ Fibonacci transitions, up to a front of $1{,}346{,}269$ disks. Yet the stages are
slowly coming apart. For each stage $j$ look at the triangles that create the new vectors of that
stage, and record how far apart they are in height, measured by the logarithm of the diameter. That
spread is $0.050$ at stage $12$ and $0.072$ at stage $27$. One stage of growth shrinks the diameter by a
factor of about $\varphi=(1+\sqrt5)/2$, a step of $\log\varphi\approx0.48$ in log diameter. If the spread
keeps growing, one part of the front will eventually be a whole stage ahead of another, and the
transitions can no longer be told apart as successive stages. Figure~\ref{fig:spread} shows the spread
for three rates.

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[width=0.72\textwidth,height=5.2cm,xlabel={stage $j$},ylabel={spread of $\log d$ in stage $j$},
  xmin=5,xmax=28,ymin=0,ymax=0.16,legend pos=north west,legend style={font=\small,draw=none},
  tick label style={font=\small},label style={font=\small}]
\addplot[thick,mark=*,mark size=1.2pt] table[row sep=\\] {
1 0.026317\\
2 0.031758\\
3 0.040888\\
4 0.044710\\
5 0.068228\\
6 0.070566\\
7 0.071311\\
8 0.072440\\
9 0.072584\\
10 0.093600\\
11 0.085844\\
12 0.087759\\
13 0.091548\\
14 0.096560\\
15 0.100413\\
16 0.106226\\
17 0.106616\\
18 0.108989\\
19 0.113311\\
20 0.117993\\
21 0.118676\\
22 0.124058\\
23 0.127121\\
24 0.129938\\
25 0.133063\\
26 0.137356\\
27 0.147601\\
};
\addplot[thick,dashed,mark=square*,mark size=1.2pt] table[row sep=\\] {
1 0.017142\\
2 0.020649\\
3 0.037572\\
4 0.038101\\
5 0.039283\\
6 0.039176\\
7 0.041092\\
8 0.047047\\
9 0.044854\\
10 0.049025\\
11 0.047315\\
12 0.050288\\
13 0.054279\\
14 0.051866\\
15 0.057754\\
16 0.058206\\
17 0.058191\\
18 0.061032\\
19 0.060315\\
20 0.060315\\
21 0.063511\\
22 0.064948\\
23 0.064471\\
24 0.067306\\
25 0.070676\\
26 0.069395\\
27 0.072071\\
};
\addplot[thick,dotted,mark=triangle*,mark size=1.4pt] table[row sep=\\] {
1 0.006633\\
2 0.007993\\
3 0.009921\\
4 0.016825\\
5 0.015907\\
6 0.018287\\
7 0.019349\\
8 0.015148\\
9 0.018161\\
10 0.021712\\
11 0.021150\\
12 0.022047\\
13 0.023182\\
14 0.024438\\
15 0.024643\\
16 0.025403\\
17 0.025242\\
18 0.026019\\
19 0.026347\\
20 0.026597\\
21 0.029345\\
22 0.029495\\
23 0.027858\\
24 0.028593\\
25 0.029236\\
26 0.030098\\
27 0.030721\\
};
\legend{$h=0.08$,$h=0.05$,$h=0.02$}
\end{axis}
\end{tikzpicture}
\caption{Spread of $\log d$ over the triangles of each stage, from the lattice $(1,2)$ front at
$\beta=0.45$, computed by direct Euclidean simulation (\texttt{verify/desync\_euclid.cpp}). The simulator places
each disk at the lowest of the local candidates on the current front and checks overlap against nearby
front disks; it is an illustration, not a global search, and Theorem~\ref{thm:finite} is what justifies
the locality for small $h$. All three runs are clean monotone Fibonacci sequences to stage $27$. The spread grows roughly linearly; a stage is $\log\varphi
\approx0.48$ wide.}\label{fig:spread}
\end{figure}

\subsection*{Results} The first result says that the regular start does what the monotone scenario
asks, for any fixed number of transitions. Write $F_1=F_2=1$, $F_{k+2}=F_{k+1}+F_k$ and $h=-c>0$ for the
rate. The lattice front $F(\beta,0)$ is defined in Section~\ref{sec:model}.

\begin{theorem}[Finite guarantee]\label{thm:finite}
Let $0.40\le\beta\le0.52$ and $N\ge1$. If $0<h<10^{-8}/F_{N+4}$, the stack grown from the lattice front
$F(\beta,0)$ makes $N$ successive monotone Fibonacci transitions. Every placement up to the end of the $N$th is a
rhombus or a triangle, and the front at the end of stage $j$ has $F_{j+4}$ vectors.
\end{theorem}

For each $N$ this gives a positive threshold, which is the finite statement expected
in~\cite[p.~29]{GDD} for these fronts. The threshold shrinks like $\varphi^{-N}$. The second result shows
that, at three rates, a fixed rate does not give every $N$.

\begin{theorem}[Breakdown, computer-assisted]\label{thm:break}
Let $\beta=9/20$. From the lattice front $F(\beta,0)$ the stack cannot complete $230$ consecutive
monotone Fibonacci transitions when $h=2/25$, $700$ when $h=1/20$, or $1430$ when $h=1/50$. Each
statement holds on an open neighbourhood of the parameters. In particular a threshold on $h$ that works for
every $N$ at this bearing, if one exists, is smaller than $1/50$.
\end{theorem}

The proof does not find a pentagon. It shows that a triangle belonging to stage $j+1$ is forced to lie
below a triangle of stage $j$, which a monotone transition forbids (Section~\ref{sec:break}). So the
theorem says nothing against the weaker, non-monotone notion of~\cite{GDD}, and it leaves open whether a
uniform threshold below $1/50$ exists; certified failures at a sequence of rates tending to zero would
settle that. The
third result explains why no first-order drift law is available.

\begin{theorem}[Fixed-stage spread]\label{thm:fixed}
Let $\beta=9/20$ and let $W_j$ be the spread of $\log d$ over the triangles of stage $j$. As $h\to0$,
$W_3/h$ has both $2\sqrt3/7$ and $\sqrt3/2$ as limit points. Along a sequence with $W_3/h\to\sqrt3/2$ one has
$W_4/h\to7\sqrt3/(2\sqrt{129})<\sqrt3/2$.
\end{theorem}

At any fixed stage the spread is of order $h$, but its size depends on a phase that rotates as $h$
changes, and it can shrink from one stage to the next. Over many stages the growth looks like $h^2$
per stage (Section~\ref{sec:drift}), which suggests the following.

\begin{conjecture}\label{conj:drift}
For $\beta$ in a neighbourhood of $9/20$ there are constants $a,A>0$ such that for all small $h>0$ the
lattice stack makes at least $a/h^2$ and at most $A/h^2$ consecutive monotone Fibonacci transitions.
\end{conjecture}

\subsection*{The key idea} The proofs use one change of coordinates (Section~\ref{sec:hyp}). Measure
depth $t$ downward from the height where the diameter would vanish, and shrink heights by
$s=\sqrt{1-h^2/4}$. Then two disks touch exactly when their centres are at hyperbolic distance
$\ell=2\arsinh(h/(2s))$ in the upper half-plane with coordinate $t$. The shrinking-disk stack becomes a
packing of equal disks in hyperbolic geometry, growing toward the ideal boundary, and the local moves
become exact hyperbolic constructions: the triangle is equilateral with side $\ell$, the rhombus is a
geodesic rhombus. Everything that depends on $h$ is in the curvature of the edges. That makes the
deviations from the constant-diameter picture explicit, and it is what lets us track the order of
events through $N$ stages.

\subsection*{Relation to earlier work} The companion paper~\cite{JandhyalaV3} shows that the
conjecture of~\cite{GDD} fails when irregularity and rate are bounded separately: near every nearly
hexagonal front with word $D^mU^n$, $m,n\ge2$, $n/2<m<2n$, there are irregular fronts, with all deviations
small, whose first new disk is a pentagon. That
obstruction uses irregularity. Theorem~\ref{thm:finite} shows that with no irregularity there is no
obstruction at a fixed $N$, and Theorem~\ref{thm:break} shows that the stack manufactures its own
irregularity, slowly, from the lattice start. Gol\'e and Douady proved convergence results for the
model at constant diameter~\cite{GD}. Atela and Gol\'e showed that a phyllotactic tiling with parastichy
numbers $(m,n)$ contains $mn$ points between a point and its period translate~\cite[Theorem~1,
Proposition~4.6]{AtelaGole}, and that at constant diameter a stacking orbit whose top fronts keep the
numbers $(m,n)$ for about $3m^2n$ steps is a segment of such a tiling, periodic with period
$mn$~\cite[Proposition~6.4, Theorem~3]{AtelaGole}; the lap construction of Section~\ref{sec:fixed} is the variable-diameter
counterpart, with the drift of the phase as the new ingredient. Atela, Gol\'e and Hotton~\cite{AGH} analysed a
related model in which each new organ is placed where its least distance to the existing ones is
largest; that maximin rule differs from lowest-contact stacking.
Swinton showed that disk stacking with a varying rate reproduces Fibonacci and non-Fibonacci counts
seen in sunflowers~\cite{Swinton2024}. Hyperbolic geometry appears elsewhere in phyllotaxis on the
space of lattices, through the action of $SL(2,\mathbb Z)$ on the upper half-plane, and Sadoc, Charvolin and
Rivier studied phyllotaxis on surfaces of constant negative curvature~\cite{SadocCharvolinRivier}. Here it
appears on the physical stack, through the classical fact that Euclidean circles whose radii are
proportional to their height above a line are hyperbolic circles of a single radius~\cite[Ch.~7]{Beardon}.

\subsection*{Plan} Section~\ref{sec:model} recalls the model and makes the order of events in a
Fibonacci transition precise. Section~\ref{sec:hyp} sets up the hyperbolic picture and the local
formulas. Section~\ref{sec:finite} proves Theorem~\ref{thm:finite}, Section~\ref{sec:fixed} proves
Theorem~\ref{thm:fixed}, and Section~\ref{sec:break} proves Theorem~\ref{thm:break}.
Section~\ref{sec:drift} collects the evidence for Conjecture~\ref{conj:drift} and discusses what may
survive after the stages overlap.

\section{The model and the order of events}\label{sec:model}

We follow the conventions of~\cite{GDD,JandhyalaV3}. Work on the cylinder $\R/\Lambda\mathbb Z\times\R$
with height $y$. A disk centred at height $y$ has diameter
\begin{equation}\label{eq:diam}
d=b_0+c\,y,\qquad c=-h<0,
\end{equation}
so higher disks are smaller and $h$ is the rate of decrease per unit height; we take $0<h<2$, and only
heights where $d>0$ are used. Two disks touch when the distance between their centres is the mean of their
diameters. A \emph{front} is a closed chain of touching disks on top of the stack that winds once around
the cylinder; lifted to the plane it is a periodic piecewise linear graph through the centres. Each new
disk is placed at the lowest position strictly above this graph where it touches two disks of the stack
and overlaps none, periodic images included. The condition \emph{above the graph} matters: already at
$h=0$ there are lower positions below the seed that touch two disks and overlap none. When several
distinct positions tie for lowest, any of them may be chosen, and our statements hold for every choice.
When one position touches three front disks (a \emph{triple contact}), we follow~\cite{JandhyalaV3} and
count the placement as a triangle on the shallower of the two edges. Read from left to right, the vectors of a front are \emph{down} or \emph{up} according to the sign of
their vertical component, and $(m,n)$ counts the down and up vectors. A \emph{notch} is a down vector
followed by an up vector.

A new disk touching front disks $z_a$ and $z_b$ replaces the disks strictly between them. It is a
\emph{triangle} (T) when $b=a+1$, so one vector is replaced by two; a \emph{rhombus} (R) when $b=a+2$, so a
notch $D,U$ becomes $U',D'$; and a \emph{pentagon} (P) when $b=a+3$.

\begin{definition}[Lattice front]\label{def:front}
For $\beta\in(0,\pi/6)$ the front $F(\beta,0)$ has three disks obeying~\eqref{eq:diam}, with centres
$P_0,P_1,P_2$ and vectors $D=P_1-P_0$, $U_1=P_2-P_1$, $U_2=P_0+\Lambda-P_2$, each joining touching disks.
Both up vectors have bearing $\beta$ above the horizontal, and the down vector is fixed by vertical closure,
$\Imag(D+U_1+U_2)=0$. The circumference is $\Lambda=\Real(D+U_1+U_2)$. We use $F(\beta,0)$ only when it
is \emph{admissible}: apart from the touching pairs, no two of its disks overlap, periodic images included.
\end{definition}

Admissibility can fail for large $h$: at $\beta=0.52$ and $h=1.9$ two images of the seed overlap. It holds
wherever we use the front. For Theorem~\ref{thm:finite} it is part of Lemma~\ref{lem:clear}, applied to
the seed. A direct computation (\path{verify/seed_admissible.py}) gives a ratio of centre distance to mean
diameter of at least $1.03$ over the non-touching pairs for $0.40\le\beta\le0.52$ and $h\le0.2$, and at
least $1.42$ at $\beta=9/20$ and the three rates of Theorem~\ref{thm:break}.

Because the three diameters differ, $|U_1|\ne|U_2|$ when $h>0$, so $\Lambda\ne\Real(D+2U)$ in general.
The model is invariant under scaling the plane (with $b_0$ scaled and $h$ kept), so the front is fixed up to
scale and horizontal translation; in the hyperbolic coordinates of Section~\ref{sec:hyp} we normalise the
depth of the top seed to $t=1$.

This is the front $F(\beta,\eps)$ of~\cite{JandhyalaV3} with $\eps=0$. At $c=0$ it is a piece of the
$(1,2)$ rhombic lattice, with notch angle $\pi-\beta-\arcsin(2\sin\beta)$, which lies between $66^\circ$ and
$106^\circ$ for $0.40\le\beta\le0.52$. A second convention gives the three seed disks a common diameter and
lets the law~\eqref{eq:diam} start at the highest seed; Theorem~\ref{thm:finite} holds for it too
(Remark~\ref{rem:seed}).

Gol\'e, Dumais and Douady~\cite[pp.~19--21]{GDD} distinguish two notions. A \emph{monotone} Fibonacci
transition from a front with $(m,n)$ is a sequence of $n$ triangle transitions, one on each up vector, with
rhombic phases between them and no pentagon, ending at $(m+n,n)$; the next transition exchanges the roles
of up and down. The family that splits is the larger one, here the up vectors, whose count $n$ stays
fixed during the transition. A (weak) Fibonacci transition from $(m,n)$ with $n>m$ also ends at
$(m+n,n)$ with the number $n$ of up vectors constant throughout, but it may contain pentagons, each paired
with a compensating triangle, so that the down count can fall and rise again on the way. Their monotone golden-ratio scenario (MGRS) is a stack that eventually makes only monotone Fibonacci
transitions. We work throughout with monotone transitions and call them sequential, following~\cite{JandhyalaV3}. From
$F(\beta,0)$ the first is $(1,2)\to(2,2)\to(3,2)$. The word sequential matters for
Theorem~\ref{thm:break}, so we make the order of events explicit with labels.

\begin{definition}[Stage labels]\label{def:labels}
Give the two up vectors of $F(\beta,0)$ the label $1$ and the down vector the label $2$. A rhombus passes
each label to the new vector of the same sign. A triangle on a vector with label $j$ gives the label
$j+2$ to the new vector of the same sign and $j+1$ to the new vector of the opposite sign. A triangle on
a vector with label $j$ belongs to \emph{stage} $j$.
\end{definition}

The labels count ahead: a vector labelled $j$ is the one that will split in stage $j$. If the stack makes
$N$ successive Fibonacci transitions, the triangles of stage $j$ are exactly the triangles of the $j$th
transition, and the $j$th transition contains $F_{j+2}$ triangles. Figure~\ref{fig:labels} shows the
first moves.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.15cm,y=1.15cm,every node/.style={font=\small}]
\begin{scope}
\coordinate (a) at (0,0.62); \coordinate (b) at (0.55,-0.25); \coordinate (c) at (1.45,0.18); \coordinate (d) at (2.35,0.62);
\draw[thick] (a)--(b)--(c)--(d);
\foreach \p in {a,b,c,d} \fill (\p) circle (1.6pt);
\node[left] at ($(a)!0.5!(b)$) {$2$}; \node[below right] at ($(b)!0.5!(c)$) {$1$}; \node[below right] at ($(c)!0.5!(d)$) {$1$};
\node at (1.2,-0.9) {$F(\beta,0)$: $(1,2)$};
\end{scope}
\begin{scope}[xshift=3.6cm]
\coordinate (a) at (0,0.62); \coordinate (b) at (0.55,-0.25); \coordinate (c) at (1.45,0.18); \coordinate (d) at (2.35,0.62);
\coordinate (t) at (0.67,0.95);
\draw[thick] (a)--(b)--(c)--(d); \draw[dashed] (b)--(t)--(c);
\foreach \p in {a,b,c,d,t} \fill (\p) circle (1.6pt);
\node[above] at (t) {T};
\node at (1.2,-0.9) {stage $1$ triangle};
\node[left] at ($(b)!0.5!(t)$) {$3$}; \node[right] at ($(t)!0.5!(c)$) {$2$};
\end{scope}
\begin{scope}[xshift=7.2cm]
\coordinate (a) at (0,0.62); \coordinate (b) at (0.55,-0.25); \coordinate (c) at (1.45,0.18); \coordinate (d) at (2.35,0.62);
\coordinate (t) at (0.67,0.95); \coordinate (r) at (1.55,1.1);
\draw[thick] (a)--(b)--(t)--(c)--(d); \draw[dashed] (t)--(r)--(d);
\foreach \p in {a,b,c,d,t,r} \fill (\p) circle (1.6pt);
\node[above] at (r) {R};
\node at (1.2,-0.9) {rhombus};
\node[above left] at ($(t)!0.5!(r)$) {$1$}; \node[above right] at ($(r)!0.5!(d)$) {$2$};
\end{scope}
\end{tikzpicture}
\caption{Stage labels on the first moves from $F(\beta,0)$, drawn schematically. A label $j$ on a vector
means that vector splits in stage $j$. The triangle on the first up vector (label $1$) creates an up
vector labelled $3$ and a down vector labelled $2$; the rhombus at the new notch passes the labels on by
sign.}\label{fig:labels}
\end{figure}

\begin{lemma}[Order of events]\label{lem:order}
Suppose the stack from $F(\beta,0)$ makes $N$ successive Fibonacci transitions, and read every front from
left to right. Then during these transitions
\begin{enumerate}
\item each new disk is at least as high as both disks it touches, and the front graph never descends;
\item the heights of successive new disks are nondecreasing;
\item every triangle of stage $j$ is placed before every triangle of stage $j+1$, for $j<N$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) A rhombus replaces a notch $D,U$ by $U',D'$. A triangle in a Fibonacci transition raises the count of
one family by one and keeps the other, so its two new edges have opposite signs; since the new centre lies
above the old edge, they are an up edge followed by a down edge. In both cases the new centre is above
both parents and the new graph lies on or above the old one. (2) If a new disk were lower than the previous one, both of its parents would already have been
present at the previous step and the position would already have been admissible and lower, contradicting
the choice of the previous disk. (3) In a sequential transition every up vector of the current orientation
splits once before any vector created in that transition splits. By Definition~\ref{def:labels} the
vectors present at the start of stage $j$ that split during it are exactly those labelled $j$, and the
vectors labelled $j+1$ are created or inherited during stage $j$ and split only in the next transition.
\end{proof}

Parts (2) and (3) together give the contradiction used in Theorem~\ref{thm:break}: if a triangle of stage
$j+1$ is forced to lie strictly below a triangle of stage $j$, then $j$ and $j+1$ cannot both be completed
sequentially.

\section{The hyperbolic picture}\label{sec:hyp}

At constant diameter the local moves are Euclidean: a triangle transition adds an equilateral triangle,
a rhombus transition adds a rhombus. With shrinking disks these shapes are distorted by amounts of
order $h$, and the distortion accumulates. The point of this section is that the distortion disappears
in the right geometry.

\subsection{Contact as hyperbolic distance} Put
\[
s=\sqrt{1-h^2/4},\qquad v=s\,y,\qquad t=\frac{s\,d}{h}=\frac{s\,b_0}{h}-v ,
\]
so $t>0$ is a rescaled depth below the height at which the diameter would vanish. Give the region $t>0$
of the $(x,t)$ plane the metric $(dx^2+dt^2)/t^2$, the upper half-plane model $\Hyp$ of the hyperbolic
plane, drawn upside down: increasing height means decreasing $t$, toward the ideal boundary $t=0$.

\begin{lemma}[Contact identity]\label{lem:contact}
Two disks with centres $z_i,z_j$ obeying~\eqref{eq:diam} touch if and only if the hyperbolic distance
between their centres is
\[
\ell=2\arsinh\frac{h}{2s},
\]
and they overlap if and only if that distance is less than $\ell$.
\end{lemma}

The lemma is an instance of a classical fact. In the upper half-plane, a Euclidean disk whose centre is
at height $\tau$ above the boundary and whose radius is $k\tau$, $0<k<1$, is the hyperbolic disk of radius
$\artanh k$ centred at height $\sqrt{1-k^2}\,\tau$~\cite[Ch.~7]{Beardon}. Measure the
original Euclidean picture by the depth $\tau=d/h$ below the line where the diameter vanishes: a disk of the
stack has its Euclidean centre at depth $d/h$ and radius $(h/2)(d/h)$, so $k=h/2$, and its hyperbolic centre
is at depth $s\,d/h=t$, which is the point $(x,t)$ above. Two such disks touch exactly when their hyperbolic
centres are $2\artanh (h/2)=\ell$ apart.
Hyperbolic geometry has been used before for physical phyllotaxis, on curved growth surfaces, by Sadoc,
Charvolin and Rivier~\cite{SadocCharvolinRivier}. What we add is the application to the lowest-contact
stacking rule with linearly shrinking disks, and the exact local formulas that follow from it. For
completeness we give the short computation.

\begin{proof}
Write $\Delta x,\Delta y$ for the coordinate differences. Since $d_i-d_j=-h\Delta y$,
\[
\Bigl(\frac{d_i+d_j}{2}\Bigr)^2=d_id_j+\frac{h^2\Delta y^2}{4},\qquad\text{so}\qquad
\Delta x^2+\Delta y^2-\Bigl(\frac{d_i+d_j}{2}\Bigr)^2=\Delta x^2+\Delta v^2-d_id_j .
\]
The left side is zero for touching disks and negative for overlapping ones. On the right,
$d_id_j=(h^2/s^2)\,t_it_j$ and $\Delta v=-\Delta t$. The hyperbolic distance $r$ satisfies
$\cosh r=1+(\Delta x^2+\Delta t^2)/(2t_it_j)$, so touching is $\cosh r=1+h^2/(2s^2)$, which is
$\sinh(r/2)=h/(2s)$, and overlap is $r<\ell$.
\end{proof}

Read in words: after the rescaling, a disk of the stack is replaced by its centre, and the rule
\emph{touch but do not overlap} becomes \emph{keep hyperbolic distance at least $\ell$, with equality for
contacts}. The stack is a packing of hyperbolic disks of one radius $\ell/2$. The period
$x\mapsto x+\Lambda$ is a hyperbolic isometry, so the stack lives on a hyperbolic cusp, whose horocyclic
circumference $\Lambda/t$ grows as the stack rises; that growth is what makes room for more and more
disks per turn. We write
\[
C=\cosh\ell=1+\frac{h^2}{2s^2},\qquad S=\sinh\ell=\frac{h}{s^2},\qquad k=\frac hs ,
\]
the last being the Euclidean length of a contact chord between centres at depth $1$. The set of
points at hyperbolic distance less than $\ell$ from a centre is a Euclidean open disk, and in particular
strictly convex. We call it the \emph{forbidden disk} of that centre.

\subsection{Edges} We draw fronts with straight chords in the $(x,v)$ plane, and measure angles at
vertices along geodesics. Geodesics of $\Hyp$ are arcs of circles centred on $t=0$, so a contact edge
leaves its first endpoint and arrives at its second at slightly different angles.

\begin{lemma}[Edge geometry]\label{lem:edge}
Let a contact edge have chord direction $\theta$ in the $(x,v)$ plane, measured from the positive
$x$-axis. Its geodesic leaves the first endpoint at angle $\theta-w$ and arrives at angle $\theta+w$, where
\[
\tan w=\frac{\Delta x}{t_i+t_j},\qquad \sin w=\frac h2\cos\theta .
\]
The depth ratio along the edge is $\log(t_i/t_j)=2\arsinh\bigl((k/2)\sin\theta\bigr)$, and
$|w|\le\arcsin(h/2)<h$.
\end{lemma}

\begin{proof}
Let $R$ be the radius of the geodesic circle, so the chord has length $2R\sin w$ and the endpoint
tangents make angle $w$ with it. The perpendicular from the chord midpoint to the centre has length
$R\cos w$, and its vertical component reaches the boundary, so $R\cos w\cos\theta=(t_i+t_j)/2$. With
$\Delta x=2R\sin w\cos\theta$ this gives $\tan w=\Delta x/(t_i+t_j)$. Then
$\sin^2w=\Delta x^2/((t_i+t_j)^2+\Delta x^2)$, and $(t_i+t_j)^2=\Delta v^2+4t_it_j$, so the denominator is
$\Delta x^2+\Delta v^2+4t_it_j$. By Lemma~\ref{lem:contact} the squared chord is $k^2t_it_j$, so the
denominator is $k^2t_it_j(1+4/k^2)=4k^2t_it_j/h^2$, using $s^2+h^2/4=1$. Hence
$\sin^2w=(h^2/4)\cos^2\theta$. For the depth ratio, $t_i-t_j=\Delta v=k\sqrt{t_it_j}\sin\theta$, which is
$2\sinh(\tfrac12\log(t_i/t_j))=k\sin\theta$.
\end{proof}

\subsection{The two moves} Let $\alpha$ be the angle of the hyperbolic equilateral triangle with side
$\ell$. By the hyperbolic law of cosines $C=C^2-S^2\cos\alpha$, so
\begin{equation}\label{eq:alpha}
\cos\alpha=\frac{C}{1+C},\qquad 0<\frac\pi3-\alpha<h^2,\qquad \gamma:=\pi-3\alpha=\frac{\sqrt3}{4}h^2+O(h^4).
\end{equation}
A triangle transition on an edge places the new centre at the third vertex of the equilateral triangle
above that edge. Its angles are all $\alpha$, a little less than $60^\circ$, and $\gamma$ is the angle
deficit.

A rhombus transition at a notch with upper geodesic angle $H$ reflects the bottom vertex across the
geodesic through its two neighbours. The result is a geodesic rhombus with angle $H$ at top and bottom
and angle $f$ at the two sides (Figure~\ref{fig:moves}).

\begin{lemma}[Rhombus]\label{lem:rhombus}
For $\alpha\le H\le2\alpha$,
\[
\tan\frac f2=\frac{\cot(H/2)}{C},\qquad \delta:=\pi-H-f>0,\qquad 2\delta=h^2\sin H+O(h^4),
\]
both diagonals of the rhombus have length at least $\ell$, and the bottom-to-top diagonal is longer than
$\ell$ when $H<2\alpha$.
\end{lemma}

\begin{proof}
Cut the rhombus along the diagonal joining its side vertices into two isosceles triangles with legs
$\ell$, apex angle $H$ and base angles $f/2$, and cut each of those into two right triangles. In a
hyperbolic right triangle the hypotenuse $c$ and the acute angles $A,B$ satisfy $\cosh c=\cot A\cot B$,
which gives $C=\cot(H/2)\cot(f/2)$. Since $C>1$, $\tan(f/2)<\cot(H/2)=\tan((\pi-H)/2)$, so $f<\pi-H$. The
expansion of $\delta$ follows from $C=1+h^2/2+O(h^4)$. The side diagonal $b$ satisfies
$\sinh(b/2)=S\sin(H/2)$ and grows with $H$; at $H=\alpha$ it equals $\ell$. The half of the other diagonal,
$a$, satisfies $\cosh a=C/\cosh(b/2)$; at $H=2\alpha$ the rhombus is two equilateral triangles sharing that
diagonal, so its length is $\ell$ there and larger for smaller $H$.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.25cm,y=1.25cm,every node/.style={font=\small}]
\begin{scope}
\draw[dashed] (-0.3,2.3)--(3.6,2.3) node[right] {$t=0$};
\foreach \x/\t in {0/1.6,1.13/1.3,2.05/1.06,2.8/0.86}{\draw[fill=black!8] (\x,2.3-\t) circle ({0.33*\t});}
\draw[-{Latex[length=2mm]}] (3.25,0.4)--(3.25,1.9) node[midway,right] {height};
\node at (1.5,-0.55) {(a) disks shrink toward $t=0$};
\end{scope}
\begin{scope}[xshift=5.4cm]
\coordinate (B) at (1,0); \coordinate (L) at (0,1.05); \coordinate (Rt) at (2,1.05); \coordinate (T) at (1,2.1);
\draw[thick] (L) to[bend right=8] (B); \draw[thick] (B) to[bend right=8] (Rt);
\draw[thick,dashed] (L) to[bend left=8] (T); \draw[thick,dashed] (T) to[bend left=8] (Rt);
\draw[gray] (L) to[bend left=6] (Rt);
\foreach \p in {B,L,Rt,T} \fill (\p) circle (1.6pt);
\node[below] at (B) {bottom}; \node[above] at (T) {new top};
\node at (1,0.42) {$H$}; \node at (1,1.68) {$H$}; \node at (0.36,1.27) {$f$}; \node at (1.64,1.27) {$f$};
\node[align=center] at (1,-0.6) {(b) rhombus:\\ $H+f=\pi-\delta$};
\end{scope}
\begin{scope}[xshift=9.9cm]
\coordinate (A) at (0,0.2); \coordinate (Bq) at (1.6,0.75); \coordinate (Q) at (0.55,1.85);
\draw[thick] (A) to[bend right=6] (Bq); \draw[thick,dashed] (A) to[bend left=6] (Q); \draw[thick,dashed] (Q) to[bend left=6] (Bq);
\foreach \p in {A,Bq,Q} \fill (\p) circle (1.6pt);
\node at (0.5,0.62) {$\alpha$}; \node at (1.15,0.88) {$\alpha$}; \node at (0.62,1.45) {$\alpha$};
\node[align=center] at (0.8,-0.6) {(c) triangle:\\ $3\alpha=\pi-\gamma$};
\end{scope}
\end{tikzpicture}
\caption{(a) Disks whose diameter is proportional to depth $t$ below the line $t=0$ are hyperbolic disks
of one radius. (b) A rhombus transition is a geodesic rhombus with angle sum $2\pi-2\delta$; the defect
$2\delta\approx h^2\sin H$ is the hyperbolic area. (c) A triangle transition is a geodesic equilateral
triangle with defect $\gamma\approx\sqrt3h^2/4$. The defects are the only trace of the rate in the local
geometry, and they drive the bookkeeping of Section~\ref{sec:finite}.}\label{fig:moves}
\end{figure}

\subsection{Update formulas} For computation it is convenient to record each edge by its initial geodesic
tangent $a$ in the $(x,v)$ plane. By Lemma~\ref{lem:edge}, $a=\theta-w$ and $\sin w=(h/2)\cos(a+w)$, so the
terminal tangent is
\[
E(a)=a+2\arctan\frac{h\cos a}{2+h\sin a}.
\]

\begin{lemma}[Local updates]\label{lem:updates}
Let an edge start at depth $t$ with initial tangent $a$ and put $D(a)=C+S\sin a$. Its end has depth
$t/D(a)$, and its displacement in units of $kt$ is $(\cos a,\sin a+h/2)/(sD(a))$. At a notch whose down
edge has initial tangent $a$ and whose up edge has initial tangent $b$, the upper angle is
$H=\pi+E(a)-b$, and the rhombus transition has
\[
e^{if}=\frac{S^2-(C^2+1)\cos H+2iC\sin H}{C^2+1-S^2\cos H},\qquad a'=a+f,\qquad b'=E(a')+H-\pi
\]
for the initial tangents $a'$ of the new up edge and $b'$ of the new down edge. A triangle transition on
an edge with initial tangent $a$ gives $a'=a+\alpha$ and $b'=E(a')+\alpha-\pi$. Reading a front from right to
left and reflecting replaces $a$ by $-E(a)$.
\end{lemma}

\begin{proof}
Along a geodesic leaving depth $t$ at angle $a$ above the horizontal, toward the boundary, the depth after
hyperbolic length $r$ is $t/(\cosh r+\sinh r\sin a)$ and the horizontal displacement is
$t\cos a\sinh r/(\cosh r+\sinh r\sin a)$. At $r=\ell$ these give the first two claims. The formula for
$e^{if}$ is Lemma~\ref{lem:rhombus} written with $\cos f=(1-\tau^2)/(1+\tau^2)$ and
$\sin f=2\tau/(1+\tau^2)$ for $\tau=\tan(f/2)$, using $C^2-1=S^2$. The new up edge leaves the left neighbour
turned by $f$ from the old down edge, and the new down edge leaves the top at angle $H$ from the arriving
up edge. The triangle case is the same with $f$ and $H$ replaced by $\alpha$. Reflection reverses the
orientation of every edge and exchanges initial and terminal tangents.
\end{proof}

These formulas were checked against direct Euclidean placement of the disks by
\path{verify/local_formulas.py}. At each of the rates $0.08$, $0.05$, $0.02$ and $0.01$ it draws $3000$
random edges, keeps only valid configurations (rightward edges whose outputs have the signs of
Lemma~\ref{lem:updates}), and asserts a residual below $10^{-10}$ for the
edge formula, the reflection and Lemma~\ref{lem:updates}; this gave between $2756$ and $2787$ rhombi and
between $1403$ and $1514$ triangles per rate. The script also checks Lemma~\ref{lem:contact} symbolically.
Seven planted errors in the formulas are each rejected by it.

\section{The finite guarantee}\label{sec:finite}

\subsection*{Strategy} At constant diameter a rhombus or triangle move changes only the two edges it
uses, and the decision between them depends only on the notch angle. With shrinking disks two things go
wrong: the edge directions drift, and a move far away could in principle become lower than the local one.
We control both with a single family of real numbers attached to the edges, the \emph{labels}. What makes them work is that each move has a fixed angle defect, $2\delta$ for a rhombus and $\gamma$ for a triangle (Figure~\ref{fig:moves}), and the labels move by exactly these defects. In the
hyperbolic picture the labels change by explicit amounts at each move (Lemma~\ref{lem:labelupdate}), and a
small system of inequalities between them is preserved exactly, for any rate (Lemma~\ref{lem:invariant}).
The only place where $h$ must be small is in converting labels back into edge directions: the
conversion loses the total turning $K$ of the front, which is at most $2h$ per vector. A front with $M$
vectors therefore needs $Mh$ small, and that is where $F_{N+4}$ enters. With the directions under control,
an elementary covering argument shows that no non-local placement is lower (Lemma~\ref{lem:lowest}).

Throughout, fronts are lifted to the plane with all their periodic copies, edges are read from left to
right, and $\theta_i$, $w_i$ are as in Lemma~\ref{lem:edge} for the $i$th edge. We put
\[
K=2\sum_{\text{one period}}w_i ,\qquad e=10^{-7},\qquad L=F_{N+4},
\]
and we will use the hypothesis $h<10^{-8}/L$ only through $K<e$ and through the ratio of depths along a
period, as follows. For a front with $M\le4L$ vectors in a period, Lemma~\ref{lem:edge} gives $0<w_i<h$
for rightward edges, so
\begin{equation}\label{eq:small}
K\le2Mh<e,\qquad \frac{\max t_i}{\min t_i}\le e^{M\ell}<1+e .
\end{equation}

\subsection{Labels}
In the orientation of the current stage call the down vectors $D$ and the up vectors $U$. A triangle splits
some $U$ into a new steep up vector $X$ followed by a down vector. After the last split of a stage we
reflect horizontally and read in reverse, so that the old steep vectors $X$ become down vectors and the
old down vectors become ordinary up vectors $U$; this starts the next stage with $(n,m+n)$ in the new
orientation. Put $I_i=0$ for a down edge and $I_i=1$ for an up edge ($U$ or $X$), and define, up to a common
additive constant,
\[
z_i=\pi I_i-\theta_i+2\sum_{j<i}w_j+w_i .
\]
The sum is taken from a fixed origin on the lift, so one period adds $K$ to every label.

\begin{lemma}[Joint formula]\label{lem:joint}
If $H_i$ is the upper geodesic angle at the joint between edges $i$ and $i+1$, then
\[
z_{i+1}-z_i=H_i-\pi+\pi(I_{i+1}-I_i).
\]
In particular $z_U-z_D=H$ at a notch $D,U$, and at a peak $U,D$ the difference $z_D-z_U$ is minus the
lower angle.
\end{lemma}

\begin{proof}
Edge $i$ arrives at angle $\theta_i+w_i$ and edge $i+1$ leaves at $\theta_{i+1}-w_{i+1}$, so the upper angle
is $H_i=\pi+\theta_i+w_i-\theta_{i+1}+w_{i+1}$, and the difference of labels is exactly this minus $\pi$
plus $\pi(I_{i+1}-I_i)$.
\end{proof}

So labels are cumulative angles: the label difference between two edges adds up the upper angles between
them. For comparisons along the up family we use the adjusted labels $a_U=z_U$ and $a_X=z_X+\alpha$. The
inequalities we keep are:
\begin{enumerate}
\item[(I1)] along the down vectors the labels $z_D$ increase weakly from left to right, and so do the
adjusted labels $a$ along the up vectors;
\item[(I2)] for any down vector to the left of any up vector, $z_{\rm up}-z_D\ge\alpha$; for any up vector
to the left of any down vector, $z_{\rm up}-z_D\le2\alpha$.
\end{enumerate}
The comparisons are between any two edges of the lifted front, not only neighbours. At a notch, (I2) says
$\alpha\le H$; at a peak $U,D$ the difference $z_U-z_D$ is the lower angle, so (I2) bounds it above by
$2\alpha$. The lower bound at a peak that clearance needs is not a consequence of (I1) and (I2); it is the
historical fact (H3) below.

\subsection{The local rule}
At any notch with upper angle $H$:
\begin{enumerate}
\item if $H<2\alpha$, make the rhombus transition, which exchanges the two letters;
\item if $H\ge2\alpha$, make the triangle transition on the up edge, which will be an ordinary $U$.
\end{enumerate}

\begin{lemma}[Label updates]\label{lem:labelupdate}
With the labels of the part of the front to the left of the move unchanged, a rhombus at a notch $D,V$
(with $V=U$ or $X$) and a triangle on $U$ change the labels as
\[
\text{R}:\ (z_D,z_V)\longmapsto(z_V+\delta,\,z_D+\delta),\qquad
\text{T}:\ z_U\longmapsto(z_U-\alpha,\,z_U-2\alpha),
\]
where the new letters are $V,D$ for R and $X,D$ for T, in order. Every label to the right of the move
gains $2\delta$ for R and $\gamma$ for T. In particular $K$ grows by $2\delta$ or $\gamma$.
\end{lemma}

\begin{proof}
For R, let $z_0$ be the label of the edge before the notch and $H_0$ the angle between it and $D$. The
rhombus turns the new up edge by $f$ at the left neighbour, so the new angle there is $H_0-f$, and by
Lemma~\ref{lem:joint} the new first label is $z_D+\pi-f=z_D+H+\delta=z_V+\delta$. The new top is a peak
with lower angle $H$, so the next label is $z_V+\delta-H=z_D+\delta$. At the right neighbour the angle also
loses $f$, and the same computation shows that the next label, and hence every label after it, rises by
$-H+\delta-f+\pi=2\delta$. For T the outer angles lose $\alpha$ each and the new peak has lower angle
$\alpha$; the same substitution gives the stated labels and the gain $\pi-3\alpha=\gamma$.
\end{proof}

\begin{lemma}[Invariant]\label{lem:invariant}
If (I1) and (I2) hold before a move made by the local rule, they hold after it.
\end{lemma}

\begin{proof}
Every inequality in (I1) and (I2) is a lower bound on a difference, right label minus left label. For R,
labels to the left are unchanged, the two moved letters gain $\delta$ and labels to the right gain $2\delta$,
so every difference between letters that keep their relative order can only increase. The one pair that
changes order is the crossed pair, which now reads $V,D$ with $z_V-z_D=H\le2\alpha$, as (I2) requires. For T,
the adjusted label of the new $X$ equals the old $z_U$, so the up-family order is unchanged. The new down
label $z_U-2\alpha$ is at least the label of the down vector of the notch, because $H\ge2\alpha$, and at most
that of any down vector to its right, by the old upper bound in (I2) and the gain $\gamma$ on the right. Ups
to its left have $z\le z_U$ by (I1), ups to its right have $z\ge z_U-\alpha+\gamma$, and the new $X$ is at
least $\alpha$ above every down vector to its left. Comparisons with letters in other periodic copies reduce
to these after applying the move in each copy, which translates both labels of any pair equally when
neither is moved.
\end{proof}

The label of a split must be an ordinary $U$: at a notch $D,X$ the bounds of Lemma~\ref{lem:directions}
below give $H<2\alpha$, so the rule asks for a rhombus. At a reflection between stages, Lemma~\ref{lem:joint}
shows that the labels are negated up to a common constant, which reverses their order and exchanges the
two families, and at that moment all up vectors carry the same adjustment, so (I1) and (I2) carry over.

\subsection{From labels to directions}
The inequalities (I1) and (I2) alone do not pin down the directions: a regular seed with $\beta$ slightly
outside our range satisfies them for small $h$ and still has a down vector steeper than Table~\ref{tab:directions}
allows. The induction therefore carries three facts about the history of the front as well.

\begin{definition}[Reachable front]\label{def:reachable}
A front is \emph{reachable} if it is obtained from $F(\beta,0)$, $0.40\le\beta\le0.52$, by moves of the local
rule, with at most $4L$ vectors in a period at every step, and
\begin{enumerate}
\item[(H1)] in the orientation of the current stage, the counts at the start of the stage are
$(m,n)=(1,2)$ in stage $1$ and consecutive Fibonacci numbers with $3/2\le n/m\le5/3$ in every later stage,
and after $k$ splits of the stage they are $(m+k,n)$;
\item[(H2)] while stage $1$ has made no split, $\Delta<114^\circ$;
\item[(H3)] every peak has lower geodesic angle at least $\alpha$.
\end{enumerate}
\end{definition}

\begin{lemma}[Directions]\label{lem:directions}
Let the front be reachable and assume~\eqref{eq:small}, (I1) and (I2). Write $-p$ for the direction of any down vector and $q$ for that of
any ordinary up vector, and $\Delta=p+q$. Then
\begin{enumerate}
\item the directions of the down vectors agree within $2e$, as do the adjusted up directions
$\theta_V-\alpha[V=X]$;
\item $\alpha-e\le\pi-p-\theta_V\le2\alpha+e$ for every down and every up vector $V$;
\item in a phase with no $X$, $59.99^\circ<\Delta<120.01^\circ$, and whenever a split is called for,
$|\Delta-\pi/3|<10e$; in a phase with both $U$ and $X$ present, $|\Delta-\pi/3|<10e$ and
$|\theta_X-q-\pi/3|<3e$; in particular a notch $D,X$ has $H<2\alpha$;
\item the directions satisfy the bounds of Table~\ref{tab:directions} in Appendix~\ref{app:table}, and in
particular every new centre lies strictly above both of its parents and the left neighbour of the notch,
and the whole front lies in a sector of directions of width less than $121^\circ$.
\end{enumerate}
\end{lemma}

\begin{proof}
Within one period two down labels differ by at most $K$, by (I1) and periodicity, and the same holds for
adjusted up labels. Removing the cumulative sums $2\sum w_j+w_i$, which vary by at most $K$ over a period,
gives (1). For (2), compare a down and an up vector in both orders within one period using (I2); the
cumulative sums differ by at most $e$. Part (3) follows from (2) with $\alpha<\pi/3<\alpha+h^2$: the bounds
on $\Delta$ are $\pi-2\alpha-e$ and $\pi-\alpha+e$, and a split needs $H\ge2\alpha$, which by (2) forces
$\Delta$ to within $10e$ of $\pi/3$. In a mixed phase, (2) applied to $X$ and to $U$ gives the upper and
lower bounds on $\Delta$. Part (4) is a finite computation with the vertical closure of the front, done in
Appendix~\ref{app:table}; it uses (H1) for the ratio $n/m$ and (H2) for the first stage.
\end{proof}

\subsection{Clearance}
\begin{lemma}[Clearance]\label{lem:clear}
Under the hypotheses of Lemma~\ref{lem:directions}, no two centres of the front are at hyperbolic distance
less than $\ell$, periodic copies included. Moreover each move of the local rule produces a centre at
distance at least $\ell$ from every centre placed so far, with equality only for its two parents and, in
the triangle case at $H=2\alpha$ exactly, possibly the left neighbour of the notch.
\end{lemma}

\begin{proof}
For two edges of opposite sign meeting at a notch, (I2) gives an angle of at least $\alpha$ on the shorter
side; at a peak the lower angle is at least $\alpha$ by (H3). Two edges of like sign meet at more than $\alpha$
by Lemma~\ref{lem:directions}. The law of cosines then separates the ends of any two consecutive edges. For
three or more consecutive edges, project onto the bisector of the sector of
Lemma~\ref{lem:directions}(4): each edge contributes at least $\cos(60.5^\circ)$ times the shortest chord, and
three such contributions exceed the largest contact chord by~\eqref{eq:small}.

For the new centre $Q$, the same argument applies to the new front. An earlier centre $O$ strictly below the
old graph cannot be within distance $\ell$ of $Q$: if it were, the straight segment $OQ$ would cross some
edge $AB$ of the old graph at a point $P$. All four depths are then within a factor $1.01$ of each other;
with $u=k\min(t_O,t_Q,t_A,t_B)$ the segments $OQ$ and $AB$ have Euclidean length at most $1.01u$, and the four
cross distances are at least $u$. Let $Z$ be the endpoint of $OQ$ nearer $P$, so $|ZP|\le0.505u$. The weighted
mean of $|ZA|^2$ and $|ZB|^2$ that interpolates $A,B$ to $P$ equals $|ZP|^2+|AP|\,|PB|\le2(0.505u)^2<u^2$, a
contradiction. Vertices removed earlier lie strictly below the current graph, because rhombi are strictly
convex and graphs only rise. Finally, a new apex can touch a vertex two edges away only at an outer joint
with angle exactly $\alpha$. After a rhombus both outer notches have label difference greater than $\alpha$ by
the added $\delta$; after a triangle the right outer notch has difference at least $\alpha+\gamma$ and the
left one has difference $H-\alpha$, which equals $\alpha$ only at $H=2\alpha$. That is the triple contact,
which the convention of~\cite{JandhyalaV3} counts as a triangle on the shallower edge.
\end{proof}

\subsection{Straight cells}
The proof of the next lemma fills the region between two fronts with planar cells whose sides are
straight chords in the scaled coordinates $(x,v)$, where the forbidden region of a centre is a Euclidean
disk (Lemma~\ref{lem:contact}). These cells have the same convex shape as the geodesic ones. For a geodesic of
length at most $2\ell$ each end tangent differs from the chord by at most $3h$, by Lemma~\ref{lem:edge}. The
neighbour diagonal of a rhombus cuts it into two isosceles triangles whose base angles lie between
$29^\circ$ and $61^\circ$, from $\cos(\text{base angle})=\tanh(b/2)/\tanh\ell$ and
$\cosh b=1+(1-\cos H)\sinh^2\ell$ with $H\in[\alpha,2\alpha]$. With errors of $3h$ the two chord triangles
still lie on opposite sides of the diagonal chord, so their union is a strictly convex quadrilateral.
Triangle cells are convex as they are triangles.

\subsection{The lowest placement is local}
\begin{lemma}[Lowest placement]\label{lem:lowest}
Let a reachable front with $M\le L$ vectors satisfy the hypotheses of Lemma~\ref{lem:directions}. Make the local
proposal at every notch and let $W$ be the lowest proposed height. Then every lowest admissible placement
of the model is one of the proposals at height $W$.
\end{lemma}

\begin{proof}
First, $W$ never decreases under moves made at height $W$. A notch that survives a move keeps its proposal,
since the rule and the construction depend only on its two edges. Every newly created notch contains the
new vertex, and its proposal lies strictly above it by Lemma~\ref{lem:directions}(4). At a change of stage
only one ordinary up vector is left before the last split, so every other notch uses a steep $X$ and carries a
rhombus proposal, and reflection keeps its angle below $2\alpha$.

Now continue the graph temporarily until it is everywhere at height at least $W$: while some vertex is
below $W$, pick a lowest one, which is a notch bottom, and apply the local rule there; if that is a split,
apply the rhombus at the same bottom at once, which is allowed because the new angle $H-\alpha$ lies in
$[\alpha,2\alpha)$. Each step removes one original vertex below $W$ and adds at most one edge, so at most $M$
steps are needed, the length stays below $2M\le2L$, and~\eqref{eq:small} still applies. Each
temporary front is again reachable: its moves follow the local rule, and (H1)--(H3) are preserved by the
arguments given for them in the proof of Theorem~\ref{thm:finite}, so Lemma~\ref{lem:directions} applies to it. Every added vertex
is at height at least $W$, and an added vertex at height exactly $W$ is an original proposal.

The straight cells added in this way fill the region between the original graph and the temporary one.
We show that every point of a cell at height at most $W$ lies strictly inside the forbidden disk of an
original vertex, apart from added vertices at height $W$. Call original vertices old and added ones new.
A chord between two points of a closed forbidden disk lies strictly inside it except at its ends, by strict
convexity.
\begin{itemize}
\item In a triangle cell with bottom endpoint $P$ of the split edge, higher endpoint $B$ and apex $Q$, the
vertex $P$ is old, and its closed forbidden disk contains the cell, strictly except at $B$ and $Q$.
\item In a rhombus cell with old bottom $P$, sides $A,B$ and top $Q$, the triangle $PAB$ is covered by $P$. If
$A$ and $B$ are both old, the midpoint of $AB$ is strictly inside the forbidden disks of both, because
$|AB|$ is at most $2\sin61^\circ$ times the longer side plus $e$ of its length; splitting $ABQ$ at that midpoint
covers it by the disks of $A$ and $B$. If both are new, $ABQ$ lies at or above $W$.
\item If $A$ is old and $B$ is new, so that $v_A\le W\le v_B<v_Q$, reflect if needed so that $B$ is to the
right of $P$. Let $C$ be the point of $AQ$ at the height of $B$, and let $E$ be the reflection of $B$ in the
vertical through $P$. The geodesic angle $APE$ is less than $57^\circ+2h<\alpha$, by the bound on the slopes at
a notch in Lemma~\ref{lem:directions}(4), so $E$ lies on the forbidden circle of $P$ and strictly inside the
forbidden disk of $A$. If $C$ lies between $E$ and $B$, the part of the cell below the height of $B$ is covered
by the disk of $P$, with $C$ strictly covered by $A$. Otherwise split at $E$ and use the disk of $A$ on $ACE$
and that of $P$ on $AEB$.
\end{itemize}
Every point above the original front and at height at most $W$ lies in one of these cells, so it is
forbidden unless it is a proposal at height $W$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:finite}}
The lattice front $F(\beta,0)$ has word $D,U,U$. Its two up vectors have the same direction, so their
label difference is $2w_U\in(0,K)$. Vertical closure and the depth ratio give the sine of the down
direction within $2e$ of $2\sin\beta$, which is at most $0.994$, and the rescaling of heights moves each
direction by less than $h^2$. So $\Delta$ lies between $74^\circ$ and $114^\circ$. At the notch the label
difference is $\pi-\Delta+w_D+w_U$, and at the peak the up label minus the following down label is
$\pi-\Delta-w_U-w_D$. Both are strictly between $\alpha$ and $2\alpha$, which gives (I1) and (I2).

At the seed, (H1) and (H2) hold by the computation just made, and (H3) holds because the one peak has
lower angle $\pi-\Delta-w_U-w_D>\alpha$.

Assume inductively that the actual stack has reached a reachable front of length $M\le L$ satisfying (I1)
and (I2), and that every move so far followed the local rule. By Lemma~\ref{lem:lowest} the next placement
is a local proposal, by Lemma~\ref{lem:clear} it is admissible, and by Lemma~\ref{lem:invariant} the
invariant survives. The three historical facts survive as well. (H1) is a count of splits. For (H2), in a
rhombus of the first stage the down direction rises and the passing up direction falls, because the maps
$\theta\mapsto\theta\pm w(\theta)$ are increasing ($|w'|<2h$ by Lemma~\ref{lem:edge}); so $\Delta$ never
exceeds its value at the seed. For (H3), a new peak has lower angle $H\ge\alpha$ or $\alpha$, an old peak that
remains a peak keeps both its edges (at the outer joints of a move the changed edge changes sign, except at
the left joint of a split, which is a notch), and reflection keeps lower angles. Each move increases $K$ by $2\delta$ or $\gamma$. For fixed $h$ both have a positive lower bound on
the relevant range of $H$, while $K\le2Mh$ stays bounded as long as $M$ does, so only finitely many rhombi
can occur between splits. Since every front has a notch, the process continues; each split uses up an
ordinary $U$ of the current stage, and when none is left the stage ends with the counts $(n,m+n)$. Starting
from length $3=F_4$ the length after stage $j$ is $F_{j+4}$, so~\eqref{eq:small} holds through stage $N$.
No pentagon occurs, and the triangles of each stage are one per up vector of that stage, with rhombi in
between, which is the definition of a Fibonacci transition. \qed

\begin{remark}[The other seed convention]\label{rem:seed}
If the three seed disks have a common diameter and the law~\eqref{eq:diam} starts at the highest seed, two
seeds are off the law. A direct computation in Euclidean coordinates shows that the first two moves are
rhombi, with tops $Q_1,Q_2$ whose directions are within $50h$ of the lattice directions, and that the front
$A,Q_1,Q_2$ satisfies (I1), (I2) and the bound $\Delta<114^\circ$. From there the proof above applies, and
Theorem~\ref{thm:finite} holds for this convention with the same threshold. The computation is in the
supplementary file \path{verify/notes/finite.md}.
\end{remark}

\begin{remark}[Why the threshold depends on $N$]
The labels satisfy (I1) and (I2) exactly, for every rate. What fails for large fronts is the conversion in
Lemma~\ref{lem:directions}: it costs $K$, and if the directions stay a fixed distance from vertical then
$K\ge c_*Mh$ for a constant $c_*>0$. A threshold independent of $N$ would need cancellation between the
label increments and the cumulative turning. Section~\ref{sec:break} shows that at three particular rates
the drift does break the sequential order; whether some smaller rate works for every $N$ is open.
\end{remark}

\section{The spread at a fixed stage}\label{sec:fixed}

Theorem~\ref{thm:finite} says nothing about how the stages come apart. This section computes, for a fixed
number of stages and $h\to0$, the leading term of the spread $W_j$ of $Y=-\log(t/t_{\rm top\ seed})$ over
the triangles of stage $j$. (A range of $Y$ is the same as a range of $\log d$.) The answer is of order $h$,
with a coefficient that depends on a rotating phase, and Theorem~\ref{thm:fixed} follows by choosing two
phases. Throughout, the number of stages is fixed and $h$ is small enough for Theorem~\ref{thm:finite};
implied constants may depend on the stage.

\subsection*{Strategy} A pure phase of a stage consists of about $I_j/h$ rhombi, where $I_j$ is an
explicit integral. Grouping the rhombi into laps, in each of which every down vector passes every up
vector once, gives the rotation of the two families against each other to accuracy $O(h)$, and the
fractional part of $I_j/(m_jn_jh)$ survives in the leading term. Once that rotation is known, the order of
the letters at the moment the splits begin can be read off from a list of points on a circle, without
tracing the rhombi, and the spread of the triangle heights is the range of a lattice walk on that word.

\subsection{The cut}
At the start of each stage orient the front so that it has $m$ down and $n$ up vectors, initially
$(1,2)$. Make rhombi at every notch with $H<2\alpha$ until none is left; call the resulting front the
\emph{cut}. Then split every $U$, reflect and reverse, obtaining $(n,m+n)$.

\begin{lemma}[The cut gives the true triangles]\label{lem:cut}
For each fixed number of stages and all small $h$, the triangles produced by this schedule are, as a set
with their stage labels, the triangles of the actual stack.
\end{lemma}

\begin{proof}
At the cut the merged list of labels $z_D$ and $z_U-2\alpha$ is ordered along the word, by the stopping rule
for neighbouring $D,U$, by (I2) for $U,D$, and by (I1) within each family. So all splits are legal local moves,
taken along each run of $U$'s from the left: each split creates a down vector with label $2\alpha$ below the
split $U$, and the tail gains $\gamma$, so the next $U$ also has $H\ge2\alpha$. Swapping terminates, since each
rhombus increases $K$ by a positive multiple of $h^2$ while $K=O(h)$.

To compare with the actual order of moves, mark each edge by the stage in which it is to split. A notch uses
two edges; if its angle is below $2\alpha$ the move is a rhombus, which keeps the marks by sign, and otherwise
it splits the edge with the smaller mark (a steep $X$ cannot split, by Lemma~\ref{lem:directions}). These
rewrites depend only on the two edges, and rewrites at notches with disjoint edges commute. Take the actual
sequence of moves through the last stage considered, and move each prescribed rewrite of the schedule to the
front of the remaining sequence: until the first move touching one of its two edges the notch is unchanged,
and that first move must be at this very notch, since neither edge can belong to another notch. It exists
because one of the two edges carries the current stage mark, which no edge of the final front carries. So
the actual sequence can be reordered into the schedule without changing the final front, and the prescribed
splits exhaust the triangle counts of each stage.
\end{proof}

\subsection{Laps}
Put
\[
L(H)=\sqrt{m^2+n^2-2mn\cos H},\qquad T=L(2\pi/3),\qquad \frac{d}{dL}J\bigl(L(H)\bigr)=\frac1{\sin H},
\]
on the increasing branch $0<H<\pi$. So $L(H)$ is the length of the sum of $m$ unit down vectors and $n$ unit
up vectors meeting at angle $H$, and $J$ is a convenient reparametrisation of it. Let $H_0$ be the initial
notch angle, $\pi-\beta-\arcsin(2\sin\beta)$ in the first stage and $\pi/3$ afterwards, and $L_0=L(H_0)$. Define
\[
I=J(T)-J(L_0)=mn\int_{\pi/3}^{\pi-H_0}\frac{dx}{\sqrt{m^2+n^2+2mn\cos x}} .
\]
Write $\bar\theta_D,\bar\theta_U$ for the mean directions of the two families, $H_c=\pi+\bar\theta_D-\bar\theta_U$ and
$l=K/h$. Since the label order and $K=O(h)$ make all deviations within a family $O(h)$, and vertical
closure gives $\sum\sin\theta_i=O(h)$,
\[
l=\sum\cos\theta_i+O(h^2)=L(H_c)+O(h^2),
\]
where the linear deviations cancel within each family.

For each down vector take each up vector once in the next period to its right, and call $H_{ij}$ the label
difference; this is $\pi+\theta_{D_i}-\theta_{U_j}$ plus the distance between midpoints on a circle of
consecutive intervals of lengths $2w$. Averaging over the $mn$ pairs gives
$\frac1{mn}\sum H_{ij}=H_c+K/2+O(h^2)$. Indeed the lengths within each family differ by $O(h^2)$; with equal
lengths each endpoint contributes half its interval, and for a fixed up vector and each unordered pair of
down vectors exactly one of the two lies inside the forward arc of the other, so the pair contributes one
full interval between them. The same count holds for pairs of up vectors, and the total is half the
circumference on average.

A \emph{lap} is a block of $mn$ rhombi in which each such pair crosses exactly once. Ignoring the angle
test, laps can be scheduled in order of increasing initial distance on the lift, with periodic copies
together. When a pair is due, every up vector between them has already crossed the left down vector and
every down vector between them has crossed the right up vector, so the two are adjacent. No other edge can
enter the interval, since down vectors only move right, up vectors only left, and the order within a
family never changes. At the end of a lap each down vector has advanced $n$ places and each up vector
retreated $m$, restoring the word up to rotation; at constant diameter this is the $mn$-periodicity of
Atela and Gol\'e~\cite[Proposition~4.6, Theorem~3]{AtelaGole}, and what the variable diameter adds is the
growth of $K$ and the resulting drift of the phase. We follow this schedule until the first failed angle
test and finish the phase with any eligible rhombi. During a lap each crossing angle equals the initial
$H_{ij}$ up to $O(h^2)$, since a rhombus translates labels by $O(h^2)$ besides permuting them. By
Lemma~\ref{lem:rhombus} each rhombus adds $h^2\sin H+O(h^4)$ to $K$. Averaging the sine by Taylor's formula
and applying the midpoint rule to $J$,
\[
\Delta l=mnh\sin(H_c+hl/2)+O(h^3),\qquad \Delta J=mnh+O(h^3)
\]
over one lap. For the second, $L'(H_c)=mn\sin H_c/L(H_c)$, so $L^{-1}(l+\Delta l/2)=H_c+hl/2+O(h^2)$, and
the midpoint rule is applied to $J'$; the midpoint term $hl/2$ matters for the phase. There are $O(1/h)$
laps. After the first failed angle test $H_c\ge H_*-O(h)$, and at every pure front $H_c\le H_*+O(h)$ by the
upper bound of (I2) applied to nearby lifts. Since $l=L(H_c)+O(h^2)$ with $L'$ bounded away from zero,
$l$ varies by $O(h)$ in the rest of the phase, so $K=hl$ varies by $O(h^2)$; each rhombus adds at least a
fixed multiple of $h^2$ to $K$, so only $O(1)$ more rhombi are possible, each with $\Delta J=h+O(h^2)$ because
its angle differs from $H_c$ by $O(h)$. Writing $R$ for the number of
rhombi in the phase,
\begin{equation}\label{eq:lapcount}
J(l_{\rm cut})-J(l_{\rm start})=Rh+O(h^2).
\end{equation}
In words: after the reparametrisation $J$, every rhombus advances the front by the same amount $h$, so
counting rhombi is the same as measuring how far $J$ has moved, up to $O(h)$ in total.
Each cyclic gap between consecutive down labels grows by $(K_{\rm cut}-K_{\rm start})/m+O(h^2)$, and each gap
between up labels by the same over $n$. Only a rhombus involving one of the two ends of a gap changes it, by
$\delta$ (Lemma~\ref{lem:labelupdate}: the moved letter gains $\delta$ and letters to its right $2\delta$). Each
down vector takes part in $n$ rhombi per lap, so a down gap receives $n\delta$ from each end per lap, and
all the $\delta$ in a lap agree to $O(h^3)$; summed over the laps this is the share $1/m$ of the growth of
$K$. When a family has a single member, its gap is between two copies of it and both copies count. The
incomplete last lap costs $O(h^2)$.

\subsection{Reading the cut from a circle}
At the cut let $P$ be the sum over forward pairs of the normalised distances $(H_{ij}-2\alpha)/K$, and put
$A=P-mn/2$. Since $H_c-H_*=KA/(mn)+O(h^2)$ with $H_*=2\pi/3$ and $(J\circ L)'(H_*)=mn/T$,
\[
J(l_{\rm cut})=J(T)+hA+O(h^2).
\]
Each of the $n_{\rm old}$ splits of the previous stage adds $\gamma=\sqrt3h^2/4+O(h^4)$ to $K$, and
$\sin(\pi/3)=\sin(2\pi/3)$. With~\eqref{eq:lapcount},
\begin{equation}\label{eq:rcount}
R=\frac Ih+A-A_0+O(h),\qquad A_0=0\ \text{in the first stage},\qquad A_0=A_{\rm old}+\frac{n_{\rm old}}2\ \text{afterwards}.
\end{equation}
So a stage has $I/h$ rhombi to leading order, and the bounded correction $A-A_0$ records how far the cut and
the previous stage sit from perfect balance.

The cut word is determined by the following construction on a circle of length $T$, with positions in units
of $h$. Fix a sequence $h\to0$ along which the phases $I_j/(m_jn_jh)$ converge modulo $1$ for the finitely many
stages considered, and use their limits.
\begin{itemize}
\item In the first stage take $d=(0)$ and $u=(0,\cos\beta)$, with $b=1/2$. In later stages take the merged list
of the previous cut in reverse order with positions negated; every point gives a $u$, and the points coming
from old $U$'s also give a $d$, with $u$ placed before $d$ at a doubled point. Set $b=(\bar u-\bar d)/L_0$.
\item Add $i(T-L_0)/m$ to $d_i$ and $i(T-L_0)/n$ to $u_i$, indexing from zero, and translate the $u$ list so that
\begin{equation}\label{eq:phase}
\frac{\bar u-\bar d}{T}\equiv b-\frac{I}{mnh}\pmod 1 .
\end{equation}
Merge the two lists modulo $T$.
\end{itemize}
Read~\eqref{eq:phase} as follows: during the pure phase the up family rotates against the down family by
$I/(mnh)$ full laps, and only the fractional part of that number changes the cut word. This is the phase
that rotates as $h$ varies.
To see that this reproduces the cut, track fixed copies of the letters on the lift and let $B$ count the
pairs with $U$ before $D$ in the starting word. At the end, $P$ is the sum of the plain normalised differences
of the tracked copies plus $B+R$, because every crossing raises by one the copy index needed for one pair.
By~\eqref{eq:rcount} the normalised difference of the means is $\tfrac12+(A_0-B)/(mn)-I/(mnh)+O(h)$, which
is~\eqref{eq:phase}. In the first stage $B=0$ and the up spacing is $2w_U/h=\cos\beta+O(h^2)$. In later
stages reflection negates labels up to translation, and splitting gives $z_X=z_U-\alpha$ and
$z_D=z_U-2\alpha$, so after subtracting $\alpha$ from the reflected up labels one obtains the reversed, negated
positions above. These identities hold to leading order only: each split adds the gain $\gamma$ to the
labels to its right, so the labels carry errors $O(h^2)$, which are $O(h)$ in the normalised positions
(units of $h$), and they enter only the $O(h)$ term of~\eqref{eq:rcount}. Up to the same $O(h)$, the forward
sum is the old $P$ plus $n_{\rm old}(n_{\rm old}+1)/2$: pairs of an old down
and an old up give the old $P$ by reversal and exchange of families, two distinct old up vectors give one
per unordered pair, and each doubled point gives one because $u$ precedes $d$ there. Subtracting $mn/2$ gives
$A_0$. The gap
growth after~\eqref{eq:lapcount} gives the spacing rule. When the limiting merged gaps are all positive, the
cyclic order is stable for small $h$ along the sequence, and induction on the stage gives the cut word.

\subsection{The spread}
Form a walk on the cut word with step $+m$ at each $U$ and $-n$ at each $D$, and let $Q$ be its range over the
positions just before $U$ steps (Figure~\ref{fig:walk}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.5cm,y=0.18cm]
\draw[gray!50] (0,0)--(8,0);\draw[thick] (0,0)--(1,3)--(2,-2)--(3,1)--(4,4)--(5,-1)--(6,2)--(7,-3)--(8,0);\fill (0,0) circle (2.4pt); \fill (2,-2) circle (2.4pt); \fill (3,1) circle (2.4pt); \fill (5,-1) circle (2.4pt); \fill (7,-3) circle (2.4pt);\node[font=\scriptsize] at (0.5,9.5) {U};\node[font=\scriptsize] at (1.5,9.5) {D};\node[font=\scriptsize] at (2.5,9.5) {U};\node[font=\scriptsize] at (3.5,9.5) {U};\node[font=\scriptsize] at (4.5,9.5) {D};\node[font=\scriptsize] at (5.5,9.5) {U};\node[font=\scriptsize] at (6.5,9.5) {D};\node[font=\scriptsize] at (7.5,9.5) {U};\draw[decorate,decoration={brace,amplitude=3pt}] (8.4,1)--(8.4,-3) node[midway,right] {$Q=4$};
\draw[gray!50] (13,0)--(21,0);\draw[thick] (13,0)--(14,3)--(15,6)--(16,1)--(17,-4)--(18,-1)--(19,2)--(20,5)--(21,0);\fill (13,0) circle (2.4pt); \fill (14,3) circle (2.4pt); \fill (17,-4) circle (2.4pt); \fill (18,-1) circle (2.4pt); \fill (19,2) circle (2.4pt);\node[font=\scriptsize] at (13.5,9.5) {U};\node[font=\scriptsize] at (14.5,9.5) {U};\node[font=\scriptsize] at (15.5,9.5) {D};\node[font=\scriptsize] at (16.5,9.5) {D};\node[font=\scriptsize] at (17.5,9.5) {U};\node[font=\scriptsize] at (18.5,9.5) {U};\node[font=\scriptsize] at (19.5,9.5) {U};\node[font=\scriptsize] at (20.5,9.5) {D};\draw[decorate,decoration={brace,amplitude=3pt}] (21.4,3)--(21.4,-4) node[midway,right] {$Q=7$};
\end{tikzpicture}
\caption{The walk of Proposition~\ref{prop:walk} on the two limiting cut words of stage $3$ in
Table~\ref{tab:cuts}, with step $+3$ at each $U$ and $-5$ at each $D$. Dots mark the positions just before a
$U$ step, which are, up to a common offset, the heights of the triangle tops in units of $h\sqrt3/(2T)$;
their range is $Q$. The same
stage, at two phases, gives spreads $4$ and $7$ in these units.}\label{fig:walk}
\end{figure}

\begin{proposition}\label{prop:walk}
Along such a sequence, with all limiting merged gaps positive, $W_j/h\to Q\sqrt3/(2T)$.
\end{proposition}

\begin{proof}
At the cut the two mean directions differ by $\pi/3+O(h)$, and the vector sum of the edges with
multiplicities is horizontal up to $O(h)$. Taking cross products with that sum, the sines of the up and down
directions are $m\sqrt3/(2T)$ and $-n\sqrt3/(2T)$ up to $O(h)$. An edge changes $Y$ by $h\sin\theta+O(h^2)$, and the
rise from the left end of a split edge to its triangle top is the same for all splits up to $O(h^2)$. So, up to a
common additive offset (which may grow as $h\to0$), the heights of the triangle tops divided by $h$ are
$\sqrt3/(2T)$ times the walk at the $U$ steps, up to $o(1)$. The spread $W_j$ is a difference of two such
heights, in which the offset cancels.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:fixed}}
Let $v\in\R^4$ be the vector of the numbers $I_j/(m_jn_j)$ for the first four stages at $\beta=9/20$, so
the phase vector at rate $h$ is $v/h$ reduced modulo $\mathbb Z^4$. Any value of $v/h_0$ modulo $\mathbb Z^4$ is a
limit point of these phases as $h\to0$. Indeed, for each $M$ the pigeonhole principle applied to
$0,v,2v,\dots,M^4v$ modulo $\mathbb Z^4$ gives an integer $1\le q_M\le M^4$ with $q_Mv$ within $1/M$ of $\mathbb Z^4$,
and $1/h=1/h_0+q_M$ gives a phase within $1/M$ of the target. If the $q_M$ are unbounded this is a sequence with
$h\to0$. Otherwise some $q$ equals $q_M$ for infinitely many $M$, so $qv\in\mathbb Z^4$, and $1/h=1/h_0+kq$ with
$k\to\infty$ gives the target exactly. No independence of the four integrals is needed.

Take $1/h_0=5000$ and $1/h_0=10000$. An interval-arithmetic evaluation of the integrals $I_j$ and of the
construction above (\path{verify/phase/phase_bound.py}, checked by \path{verify/phase/check_phase.py}) gives the limiting cut words in
Table~\ref{tab:cuts}, with every limiting gap larger than $1/20$, so Proposition~\ref{prop:walk} applies. The
computation uses endpoints in $10^{-30}\mathbb Z$ with outward rounding, Machin's formula for $\pi$ with an
explicit remainder, Taylor remainders for sine and cosine, and a binomial series for the integrand with
$61$ terms (indices $0$ to $60$) and remainder at most $2^{-59}$.

\begin{table}[h]
\centering\small
\begin{tabular}{@{}rllll@{}}
\toprule
target $1/h_0$ & cut 1 & cut 2 & cut 3 & $Q$ at stage 3\\
\midrule
$5000$ & $DUU$ & $UDUUD$ & $UDUUDUDU$ & $4$\\
$10000$ & $DUU$ & $UDUDU$ & $UUDDUUUD$ & $7$\\
\bottomrule
\end{tabular}
\caption{Limiting cut words for two phase targets at $\beta=9/20$.}\label{tab:cuts}
\end{table}

At stage $3$ the counts are $(3,5)$ and $T=\sqrt{9+25+15}=7$, so the two limits of $W_3/h$ are
$4\sqrt3/14=2\sqrt3/7$ and $7\sqrt3/14=\sqrt3/2$. The same computation gives $Q=7$ at stage $4$ for both targets,
where $T=\sqrt{129}$, so along the second sequence $W_4/h\to7\sqrt3/(2\sqrt{129})\approx0.534<\sqrt3/2$. \qed

\subsection*{An independent check} Proposition~\ref{prop:walk} predicts that at small $h$ the ratio
$W_3/h$ is close to $Q\sqrt3/14$ for an integer $Q$, and $W_4/h$ close to $Q\sqrt3/(2\sqrt{129})$. The Euclidean
simulator of Figure~\ref{fig:spread}, which shares no code with the phase computation, gives at ten rates
between $9\cdot10^{-5}$ and $2\cdot10^{-4}$ the values $Q=4,6,7$ at stage $3$ (for instance $4.001$ at
$h=2\cdot10^{-4}$ and $7.03$ at $h=10^{-4}$) and $Q=7,10,11,12$ at stage $4$, each within $0.05$ of an integer
(\path{verify/phase/check_quantisation.py}).

\begin{remark}
The theorem rules out a lower bound of any power of $h$ on the growth of the spread from each stage to the
next, already at stage $3$. It leaves open a lower bound on the growth averaged over many stages, which is
what Conjecture~\ref{conj:drift} needs. The constants in~\eqref{eq:lapcount} depend on the number of crossings
in a lap, and at large stages a whole lap no longer fits into one phase, so the construction cannot be
extrapolated to a number of stages that grows like a power of $1/h$.
\end{remark}

\section{Breakdown of sequential transitions}\label{sec:break}

\subsection*{Strategy} Suppose, for a contradiction, that the stack makes $N$ sequential Fibonacci
transitions at a fixed rate. Then Lemma~\ref{lem:order} fixes the type of every move up to the order of
independent moves, and so the stack is a deterministic, if enormous, object: at $h=1/50$ the front after
$1400$ stages has more than $10^{290}$ vertices. We cannot compute it. Instead we compute two narrow patches
of it, chosen to drift up and down respectively, and show that each vertex we compute is \emph{forced}: under
the hypothesis it must occur in the actual stack, with the stage label we compute, whatever happens in the
uncomputed part. Forcing uses only disks below the vertex (Figure~\ref{fig:forcing}). Two forced triangles in the wrong order of
height then contradict Lemma~\ref{lem:order}.

Throughout this section $\beta=9/20$, the rate is one of $2/25$, $1/20$, $1/50$, and the bounds
$1.045<\alpha<1.048$ and $\ell<0.081$ hold. Depths are normalised by $t=1$ at the top seed
(Section~\ref{sec:model}), and heights are compared through $Y=-\log t$. With this normalisation the three seed
chords give circumference $\Lambda<1$, which the counting argument below uses.

\subsection{Forcing}
\begin{lemma}[Forcing]\label{lem:forcing}
Assume the stack makes $N$ sequential Fibonacci transitions and rises strictly above a point $V$ of the
$(x,v)$ plane during them, and that $V$ is higher than the highest seed. Let $A_1,A_2$ be two centres that
occur in the stack, strictly lower than $V$, at hyperbolic distance $\ell$ from $V$, one on each side, such
that the downward angle between the geodesic rays from $V$ to them is less than $2\alpha$ and each ray has a
horizontal component pointing toward its own side. Call a side \emph{flagged} if its ray makes a downward
angle $p\ge\alpha$ with the horizontal. Suppose that on each flagged side, with parent $A$, there is a third
centre $Z$ that occurs in the stack, strictly lower than $V$, with $d_\Hyp(V,Z)>\ell$, satisfying the
rectangle test~\eqref{eq:rect} below for $V$, $A$ and $Z$. Then $V$ is a centre of the stack, with $A_1$ and
$A_2$ as the two disks it touches when placed.
\end{lemma}

\begin{proof}
First, no centre $W\ne V$ of the stack at or below the height of $V$ can be within distance $\ell$ of $V$ with
its ray from $V$ between the rays to $A_1$ and $A_2$: such a ray makes an angle less than $\alpha$ with one of
the two rays, and the law of cosines shows that $W$ is then within distance $\ell$ of that parent. At radius
less than $\ell$ the same holds by strict convexity of $r\mapsto C\cosh r-S\sinh r\cos\phi$. Rays to points at
or below $V$ lie in the lower half of the tangent circle, since geodesics bend toward the boundary. On a side
whose ray has $p<\alpha$, the parent also covers every ray beyond it on that side. On a steep side the third
centre covers the rest, by Lemma~\ref{lem:rect}.

Now suppose $V$ does not occur. Consider the last moment before the stack first places a disk higher than
$V$. By Lemma~\ref{lem:order}(2) both $A_1$ and $A_2$ are already present. The point $V$ is above the front
graph, it is clear of every centre by the previous paragraph, and its contacts with $A_1$ and $A_2$ are with
front disks, because a contact chord from an old centre that crossed the front graph would contradict
clearance (the crossing argument in the proof of Lemma~\ref{lem:clear}, with depth ratio $e^{2\ell}<1.18$). So
$V$ is an admissible placement lower than the one made, a contradiction. The period exceeds what is needed
to clear the copies of $V$, since the two initial up chords alone span more than $1.7k$ horizontally.
\end{proof}

For the steep side, reflect so that the steep parent $A$ is to the right of $V$ and use units of $kt_V$:
\[
V=(0,Y_V),\quad A=(X,0),\quad Z=(x,y),\quad u=t_Z/t_V .
\]

\begin{lemma}[Steep side]\label{lem:rect}
If $0<X<0.61$, $Y_V>0.79$, $d_\Hyp(V,Z)>\ell$ and
\begin{equation}\label{eq:rect}
(j-x)^2+(\lambda-y)^2<u\bigl(1+k(Y_V-\lambda)\bigr)\quad\text{for}\ j\in\{2X,1.01\},\ \lambda\in\{0,Y_V\},
\end{equation}
then every point at or below $V$, within distance $\ell$ of $V$, whose ray from $V$ lies beyond the ray to
$A$, is strictly inside the forbidden disk of $A$ or of $Z$.
\end{lemma}

\begin{proof}
The four inequalities place the corners of the rectangle $[2X,1.01]\times[0,Y_V]$ in the forbidden disk of $Z$,
so by convexity the whole rectangle is inside. A point escaping the disk of $A$ has initial downward angle at
most $p-\alpha\le\pi/2-\alpha$; its chord from $V$ is no steeper and has length at most $e^{\ell/2}<1.042$, so
it drops by less than $0.54$ and stays above $A$, and its horizontal offset is at most $1/s<1.01$. The disk of
$A$ contains the open rectangle $0<j<2X$, $0\le\lambda\le Y_V$, so the point lies in the tested rectangle.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.6cm,y=1.6cm,every node/.style={font=\small}]
\coordinate (V) at (0,1.2); \coordinate (A1) at (-1.0,0.6); \coordinate (A) at (0.42,0.0); \coordinate (Z) at (1.45,0.45);
\fill[black!6] (V) -- (-1.25,0.45) arc[start angle=211,end angle=290,radius=1.46] -- cycle;
\fill[black!14] (0.84,0) rectangle (1.62,1.2);
\draw (0.84,0) rectangle (1.62,1.2);
\draw[thick] (V)--(A1); \draw[thick] (V)--(A); \draw[dashed] (A)--(Z);
\draw[dotted] (-1.8,1.2)--(2.3,1.2);
\node[right,font=\footnotesize] at (2.3,1.2) {height of $V$};
\foreach \p in {V,A1,A,Z} \fill (\p) circle (1.7pt);
\node[above] at (V) {$V$}; \node[left] at (A1) {$A_1$}; \node[below left] at (A) {$A$ (steep)}; \node[left] at (Z) {$Z$};
\node[font=\footnotesize] at (-0.75,0.22) {covered by parents};
\node[font=\footnotesize,align=left,right] at (1.68,0.55) {tested rectangle,\\inside the disk of $Z$};
\end{tikzpicture}
\caption{The forcing lemma. Points within distance $\ell$ of $V$ and not higher than $V$ are excluded between
the parent rays by the parents themselves, and beyond a steep parent $A$ by the forbidden disk of a third
lower centre $Z$, through the rectangle test~\eqref{eq:rect}. Only centres below $V$ are used, so $V$ is
forced by its own past.}\label{fig:forcing}
\end{figure}

\subsection{Stage labels of forced vertices}
Starting from the seed, build a list of formal cells: a rhombus on two consecutive edges with
$\alpha<H<2\alpha$, by reflecting the bottom across the geodesic through its neighbours, or an equilateral
triangle on an up edge. The list may be truncated to a subchain at any time. Certify a vertex $V$ when both
parents and any required third centre are certified, the seeds being certified, and the conditions of
Lemma~\ref{lem:forcing} hold for $V$ with these centres: its two output edges have positive horizontal
components, the up output rising and the down output falling, so that $V$ is strictly higher than both
parents and than the highest seed; the two rays from $V$ to its parents point to their own sides and meet at
less than $2\alpha$; and every flagged side carries a third centre that passes the rectangle test.

\begin{lemma}[Certified labels]\label{lem:certlabel}
Under the hypothesis of Lemma~\ref{lem:forcing}, every certified vertex occurs in the stack, created by the
same move type and with the same stage label as in the formal list.
\end{lemma}

\begin{proof}
Occurrence is Lemma~\ref{lem:forcing}, applied by induction on dependencies, all of which are lower. For a
rhombus the parents are farther apart than $\ell$, so the new disk is not a triangle on an edge between them,
and the disk below it must be the other intersection of the two contact circles, which is the prescribed
bottom. For a triangle the edge between the parents was created as specified, and while both parents survive
that edge can stop joining them only through a triangle on it, which would be $V$ itself. An edge between the
same two lifted vertices cannot be created twice, since every created edge has a new endpoint. So the input
edges, and with them the labels of Definition~\ref{def:labels}, agree with the formal ones.
\end{proof}

\subsection{The computation}
The programs carry each edge as two endpoint indices and an initial tangent, and apply the update formulas of
Lemma~\ref{lem:updates}. At each stage they perform selected rhombi and then the triangles on the retained up
edges, and reflect. Once the front is long, they keep a window of a fixed number of edges, chosen by a moving
average of heights to be as high as possible in one run and as low as possible in the other. Which moves are
selected and which window is kept are search choices and need no justification: the proof uses only the
certified cells. Each new vertex is checked to have output edges with positive horizontal components,
the up output rising and the down output falling, so it is strictly higher than both parents; by induction
from the first move, which is a rhombus with the highest seed as a parent, every new vertex is higher than
the highest seed. On each new vertex at most one side is flagged: for a rhombus the left ray is checked to
be shallow, below a threshold with fixed slack under $\alpha$, and the right ray may be flagged, for a triangle the right ray is
shallow and the left is flagged. The program's flag is conservative: it flags a ray steeper than $1.04$ in
angle, or with sine below $-0.86$, and since $\alpha>1.045$ and $\sin\alpha>0.864$, every side that is flagged
in the sense of Lemma~\ref{lem:forcing} is flagged by the program. A ray the program leaves unflagged, which
for the right ray of a rhombus may reach $1.04$ in angle or $0.86$ in sine magnitude, is below $\alpha$ and
needs no third centre. A third centre is attached when a later formal rhombus has bottom $A$ in a
chain $V,A,Z$. Then the edge $VA$ descends from $V$, and an edge descending from $V$ can only have been
created with $V$, as one of its two outputs; the program requires it to be steeper than the shallow
threshold (the thresholds of each program are listed in Appendix~\ref{app:error}), so $VA$ is the flagged output and $Z$ lies on the flagged side. The rhombus angle at $A$ exceeds $\alpha$, which
gives $d_\Hyp(V,Z)>\ell$, the program checks that $Z$ is strictly lower than $V$ (depth ratio above $1.0001$),
and it checks the rectangle test. A vertex counts as certified only when its whole dependency tree is.

The arithmetic is done in MPFR~\cite{MPFR} at fixed precision with correct rounding, with an explicit bound on
angular error carried on every edge. A fresh error allowance $B$ is added at each operation, and errors are
propagated by entrywise bounds on the Jacobians of the update maps: for the rhombus the matrix of absolute
values is at most
\[
\begin{pmatrix}0.056&1.003\\1.006&0.056\end{pmatrix},\quad
\begin{pmatrix}0.095&1.006\\1.017&0.095\end{pmatrix},\quad
\begin{pmatrix}0.022&1.0006\\1.001&0.022\end{pmatrix}
\]
for $h=1/20$, $2/25$, $1/50$ respectively, obtained from $E'=1/D$ and $f'=-2C/(C^2+1-S^2\cos H)$. Every
rhombus angle is checked to lie strictly inside $(\alpha,2\alpha)$, directly as an angle at $h=2/25$ and through
cosines at the other two rates, with a margin far larger than the error bound. Depths, or for $h=1/50$ the
logarithmic heights $Y$, are accumulated in binary64 from the high-precision directions with a bound per
step: relative error below $2\cdot10^{-5}$ on depths and absolute error below $0.011$ on $Y$, including
printing. The full error analysis, including the seed constants, the normalisation of stored unit vectors,
the reflected updates, the rescaling of error multipliers and the binary64 steps, is summarised in
Appendix~\ref{app:error}. Table~\ref{tab:cert} summarises the runs.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}lccc@{}}
\toprule
& $h=2/25$ & $h=1/20$ & $h=1/50$\\
\midrule
precision (bits) & $768$ & $1280$ & $2048$\\
fresh allowance $B$ & $10^{-190}$ & $10^{-340}$ & $2^{-1900}$\\
largest error multiplier & $<10^{88}$ & $<10^{251}$ & $<2^{1710}$\\
smallest rhombus margin & $1.66\cdot10^{-7}$ (angle) & $1.6\cdot10^{-7}$ (cosine) & $4.8\cdot10^{-9}$ (cosine)\\
smallest rectangle slack & $0.146$ & $0.171$ & $0.172$\\
compared stages & $209$, $210$ & $669$, $670$ & $1399$, $1400$\\
earlier stage, high patch & $t\in(2.31,2.33)\cdot10^{-44}$ & $t\in(1.65,1.67)\cdot10^{-140}$ & $Y\in(673.024,673.047)$\\
later stage, low patch & $t>2.93\cdot10^{-44}$ & $t>1.81\cdot10^{-140}$ & $Y<672.999$\\
certified bound on $N$ & $230$ & $700$ & $1430$\\
\bottomrule
\end{tabular}
\caption{The six certificate runs at $\beta=9/20$; $t$ is depth and $Y=-\log t$. In each column a triangle of the later stage is forced to
lie lower (greater depth, smaller $Y$) than a triangle of the earlier stage.}\label{tab:cert}
\end{table}

\subsection{Proof of Theorem~\ref{thm:break}}
Fix one of the three rates and suppose the stack makes the number of sequential Fibonacci transitions in the
last row of Table~\ref{tab:cert}. The stack must then rise above the two compared triangles and all their
dependencies. Indeed, below any depth $T_0$ the number of centres per period is bounded: in a band of depths
$[r,2r)$ centres are at least $kr$ apart, so disjoint disks of radius $kr/2$ about them give at most
$4(1+k)/(\pi k^2r)$ of them in one period (using $\Lambda<1$), and summing over $r=2^iT_0$ gives fewer than
$6600/T_0$ centres even at $h=1/50$.
The fronts at the end of the assumed transitions have $F_{N+4}$ vertices, which is more than $10^{48}$,
$10^{146}$ and $10^{299}$ respectively, far beyond this bound with $T_0=10^{-44}$, $10^{-140}$ and $10^{-293}$.
The two compared triangles have depth greater than $T_0$ after the error allowances. The bounds in
Table~\ref{tab:cert} are the recorded extrema of the forced sets widened by the tolerances of
Appendix~\ref{app:error}, two-sided where the cutoff needs it (at $h=1/50$, $Y<674<293\log10$), and
\path{check_cert.py} asserts both the inversion and the cutoff from the recorded outputs. All dependencies of
the two triangles are lower, hence deeper.
By Lemma~\ref{lem:certlabel} both compared triangles occur with the computed stage labels. The later-stage
triangle is lower than the earlier-stage one, contradicting Lemma~\ref{lem:order}. All the inequalities checked
are strict and continuous in the parameters for the fixed finite list of cells, so the contradiction persists
on an open neighbourhood. \qed

\subsection*{Replay}
With MPFR and GMP installed, from the folder \path{verify/certificate} of the deposit (assertions
enabled; the \texttt{TEST} macro must not be defined):
\begin{verbatim}
CUTOFF=1e-44  sh run_cert.sh cert.cpp  depth 209  210  350 35
CUTOFF=1e-140 sh run_cert.sh fast.cpp  depth 669  670  360 40
CUTOFF=674    sh run_cert.sh cert3.cpp Y     1399 1400 900 50 50 2048
\end{verbatim}
for $h=2/25$, $1/20$ and $1/50$. Each command builds the program, runs the upward and downward patches, and
passes both outputs to \path{check_cert.py}, which exits with an error unless every conclusion used above
holds: no failed rectangle test, positive margins, nonempty forced sets, the inversion after the error
allowances, and both targets above the cutoff. An independent rebuild and replay of all six runs reproduced
the recorded outputs byte for byte; their SHA-256 checksums are in the README of the deposit. The $h=1/50$
runs take about seven minutes each on a laptop.

\begin{remark}
The certificate does not produce a pentagon, and it does not locate the first failure: $230$, $700$ and $1430$
are upper bounds. It shows only that the stages overlap. A weaker statement in which the parastichy numbers
remain Fibonacci while different parts of the front run different stages is not excluded; see
Section~\ref{sec:drift}.
\end{remark}

\section{The rate of desynchronisation}\label{sec:drift}

Theorem~\ref{thm:break} is proved at three rates. To see how the failure stage depends on $h$ we measured
the drift between selected regions of the front over many stages. These measurements are numerical, in
binary64 without accumulated error control, and they support Conjecture~\ref{conj:drift} without proving it.

\subsection{Measured slopes} The program behind the certificates was run in plain floating point at $25$
rates from $0.002$ to $0.08$, following two patches of the front of $\lceil20/h\rceil$ edges each. Until the
front first reaches that length the whole front is followed. From then on, at each stage, after the splits,
every patch is cut back to the window of $\lceil20/h\rceil$ consecutive edges whose
central $\lceil3/h\rceil$ edges have the largest mean height (the upward patch) or the smallest (the downward
patch). Heights are measured by $Y=-\log(d/d_{\rm top})$, which increases upward, with $d_{\rm top}$ the
diameter of the top seed. Let $\bar Y_j$ be the mean of $Y$ at the left endpoints of all edges of a patch at
stage $j$, taken before the splits of that stage and, once patches are in use, after the patch is trimmed to
start on a down edge and end on an up edge. Let $d_j$ be
the difference of $\bar Y_j$ between the upward and downward patches, and $g=(d_{800}-d_{200})/600$ the drift per stage between the
selected regions. Figure~\ref{fig:slopes} shows $g$ against $h$. A least-squares fit of $\log g$ against
$\log h$ gives exponent $1.67$ on all $25$ rates, $1.76$ on the $15$ rates at or below $0.02$, and $1.85$ on
the nine at or below $0.01$; the median of $g/h^2$ over the last group is $1.17$. The scatter between
neighbouring rates is large, consistent with the phase dependence of Theorem~\ref{thm:fixed}. The rough rule
$\log\varphi/g$ for the number of stages until the two regions are a stage apart gives $147$, $580$ and
$1250$ at $h=0.08$, $0.05$ and $0.02$, below the certified bounds $230$, $700$ and $1430$ in each case.

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{loglogaxis}[width=0.7\textwidth,height=5.6cm,xlabel={rate $h$},ylabel={drift per stage $g$},
  xmin=0.0015,xmax=0.1,ymin=2e-6,ymax=2e-2,legend pos=north west,legend style={font=\small,draw=none},
  tick label style={font=\small},label style={font=\small}]
\addplot[only marks,mark=*,mark size=1.4pt] table[row sep=\\] {
0.08 0.00326955627\\
0.07 0.0062110211\\
0.06 0.00112222753\\
0.05 0.000830028511\\
0.045 0.00160557586\\
0.04 0.000504089612\\
0.035 0.00137510858\\
0.03 0.000626763162\\
0.025 0.000262988566\\
0.022 0.000370981569\\
0.02 0.000384876691\\
0.018 0.000292668843\\
0.016 0.000203653974\\
0.014 0.000151152119\\
0.012 0.000146795333\\
0.011 0.000140688041\\
0.01 6.70008775e-05\\
0.009 6.15869375e-05\\
0.008 8.26667656e-05\\
0.007 5.74391969e-05\\
0.006 9.92188187e-05\\
0.005 4.59003031e-05\\
0.004 2.9569571e-05\\
0.003 7.74651538e-06\\
0.002 4.35313859e-06\\
};
\addplot[domain=0.0015:0.1,thick] {x^2};
\addplot[domain=0.0015:0.1,dashed] {0.03*x};
\legend{measured $g$,$h^2$,$0.03\,h$}
\end{loglogaxis}
\end{tikzpicture}
\caption{Drift per stage between an upward-steered and a downward-steered window of the front, from stage
$200$ to stage $800$, at $25$ rates (\texttt{verify/drift/rates.txt}). The points follow $h^2$ more
closely than $h$, with large scatter between neighbouring rates.}\label{fig:slopes}
\end{figure}

\subsection{Where an $h^2$ comes from} Moving an averaging window by one edge changes its mean height by the
difference of the heights of the two end edges divided by the window length. Choosing between neighbouring
windows therefore gains, per stage, about one rise of size $h$ divided by a length of order $1/h$, which is of
order $h^2$. A short argument, which we record as heuristic because nothing else depends on it, gives a
gain of at least $\rho ah^2/8$ per stage when on a fraction $\rho$ of the comparisons the two end rises have
opposite signs and size at least $ah$. The difficulty
is that most of the gain is undone by the propagation of the front and the change of window between stages.

To measure this, let the \emph{score} $\sigma_j$ of a patch be the mean of $Y$ over the central
$\lceil3/h\rceil$ edges of the window chosen at stage $j$, and $\mu_j$ the average of the same quantity over all
candidate windows of that stage. With $\Delta$ denoting the difference between the upward and the downward
patch, put
\[
G=\bigl\langle\Delta(\sigma_j-\mu_j)\bigr\rangle,\qquad
G+E=\bigl\langle\Delta(\sigma_j-\sigma_{j-1})\bigr\rangle ,
\]
averages over stages $j=101,\dots,400$. So $G$ is what the choice of window gains over a typical window, $G+E$
is the actual drift of the score difference, and $E$ is what the passage from one stage to the next does to
it. Table~\ref{tab:gain} gives six of the twelve rates measured.

\begin{table}[h]
\centering\small
\begin{tabular}{@{}rrrr@{}}
\toprule
$h$ & $G/h^2$ & $E/h^2$ & $(G+E)/G$\\
\midrule
$0.08$ & $4.01$ & $-3.49$ & $0.129$\\
$0.05$ & $2.50$ & $-2.18$ & $0.132$\\
$0.02$ & $6.07$ & $-5.13$ & $0.156$\\
$0.01$ & $4.44$ & $-3.74$ & $0.159$\\
$0.004$ & $11.18$ & $-9.38$ & $0.161$\\
$0.002$ & $15.00$ & $-13.88$ & $0.075$\\
\bottomrule
\end{tabular}
\caption{Selection gain $G$ and remainder $E$ per stage, averaged over stages $101$ to $400$
(\texttt{verify/drift/decompose.txt}, which also has the rates $0.03$, $0.015$, $0.008$, $0.006$, $0.005$ and
$0.003$).}\label{tab:gain}
\end{table}

The net drift is positive at every rate measured, but only $7.5$ to $21.7$ percent of the gain survives over
the twelve rates, with no trend in $h$ that the data can resolve; the smallest rate has the smallest
fraction. A proof of Conjecture~\ref{conj:drift} along these lines needs a
positive lower bound on this fraction, uniformly in $h$, together with control of the local geometry and of
the passage from window scores to triangle heights over a number of stages that grows like $h^{-2}$. We do not
have one. The upper bound in the conjecture would follow from the lower bound on the drift; the lower bound
on the number of transitions would need a matching upper bound on the drift, which Theorem~\ref{thm:finite}
does not provide.

\subsection{What may survive overlap} The certificates show that stages overlap; they do not show that
anything else goes wrong. The Euclidean simulations, which reach stage $27$, make only rhombi and triangles among their local candidates,
and in the certificate patches the local tests succeed up to stage $1400$; neither follows the physical stack
into the region where the stages overlap, so the evidence for the following is indirect.

\begin{conjecture}[Overlapping Fibonacci]\label{conj:overlap}
For small $h$, the stack from the lattice front makes only rhombus and triangle moves, and every stage label
eventually splits. In particular every vector created eventually splits, and the number of triangles with
label $j$ is $F_{j+2}$.
\end{conjecture}

The counting part follows from the labels alone: the two initial counts and the rule of
Definition~\ref{def:labels} give the Fibonacci recurrence. What the conjecture does not give is a sequence of
global fronts with Fibonacci parastichy numbers. Once a later stage contributes a triangle before an earlier
one has finished, both counts can change during a putative transition, and the physical front need not pass
through the pairs $(F_j,F_{j+1})$.

\subsection{Discussion} For the regular lattice front the picture is now fairly complete. For any fixed number
of transitions the monotone scenario expected in~\cite[p.~29]{GDD} holds, with an explicit threshold. For an
unbounded number the monotone scenario fails at the three rates tested, through a slow desynchronisation of the front that the
lattice start generates by itself, and the evidence points to failure after about $h^{-2}$ stages. The failure
happens at depths far beyond anything a plant reaches: at $h=1/50$ the forced triangles are at
$Y\approx673$, a diameter about $e^{-673}$ times the initial one, while the spread at plant-like stages is a
small fraction of a stage (Figure~\ref{fig:spread}). Biologically the lattice start is therefore as good as
one could hope. Mathematically, whether a uniform threshold below $1/50$ exists for monotone transitions is
open; if Conjecture~\ref{conj:drift} holds it does not, and a uniform statement would then need a weaker
notion of transition, such as the weak transitions of~\cite{GDD} or Conjecture~\ref{conj:overlap}.

Three questions are left. The first is Conjecture~\ref{conj:drift} itself, which needs the retained fraction
of Table~\ref{tab:gain} to stay positive. The second is Conjecture~\ref{conj:overlap}. The third concerns
irregular starts: combining the label invariant of Section~\ref{sec:finite} with the first-disk obstruction
of~\cite{JandhyalaV3} should locate the exact boundary between the two behaviours in terms of the ratio of
irregularity to rate.

\appendix
\section{Direction bounds for Lemma~\ref{lem:directions}(4)}\label{app:table}

All directions are chord directions in the $(x,v)$ plane, in degrees. Put $r=n/m$ and
\[
q_0(\Delta,r)=\arg\bigl(r+e^{i\Delta}\bigr),\qquad p_0=\Delta-q_0 .
\]
These are the directions of a front whose $m$ down vectors all have direction $-p_0$ and whose $n$ up
vectors all have direction $q_0$, with equal lengths and $p_0+q_0=\Delta$: then $m\sin p_0=n\sin q_0$, which is
vertical closure.

For the actual front, divide the vertical closure $\sum\sin\theta_i\,|{\rm chord}_i|=0$ by one chord length.
In a phase with no $X$ the direction bounds of Lemma~\ref{lem:directions}(1) and the length ratio
in~\eqref{eq:small} give $|m\sin p-n\sin q|\le3e(m+n)$. In a phase with $k$ splits there are $m+k$ down
vectors, $n-k$ ordinary up vectors and $k$ steep ones. Pair $k$ of the down vectors with the steep ones;
since $e^{i(q-\pi/3)}+e^{i(q+\pi/3)}=e^{iq}$, each pair sums to within $20e$ of $e^{iq}$ by
Lemma~\ref{lem:directions}(3). In either case
\[
|\sin p-r\sin q|\le100e .
\]
The left side equals $|r+e^{i\Delta}|\,|\sin(q_0-q)|$, the modulus is larger than $1$, and both angles are in
the first quadrant, so $|q-q_0|<0.001^\circ$. The ratio $r$ runs through $2,3/2,5/3,8/5,\dots$, all in
$[3/2,5/3]$ after the first stage, because $r\mapsto1+1/r$ maps that interval into itself.

The function $q_0$ decreases in $r$, and its derivative in $\Delta$ is
$(1+r\cos\Delta)/(1+2r\cos\Delta+r^2)$, which lies between $0$ and $1$ on the ranges used. Also
$p_0-q_0=2\arctan\bigl(\tfrac{r-1}{r+1}\tan\tfrac\Delta2\bigr)$. Evaluating at the ends of the ranges of
$\Delta$ from Lemma~\ref{lem:directions}(3), and $\Delta\le114^\circ$ in the first phase, gives
Table~\ref{tab:directions}; the bounds are loose outward roundings.

\begin{table}[h]
\centering\small
\begin{tabular}{@{}lccc@{}}
\toprule
regime & $p$ & $q$ & bound on $|p-q|$\\
\midrule
first phase, $r=2$ & $(40,85)$ & $(19,31)$ & $56$\\
later phase with no $X$, $3/2\le r\le5/3$ & $(36,84)$ & $(21,42)$ & $48$\\
phase with $X$, or a split about to happen & $(36,42)$ & $(19,24)$ & $24$\\
\bottomrule
\end{tabular}
\caption{Outward bounds, in degrees, on the down magnitude $p$ and the ordinary up direction $q$. In a
phase with $X$ one also has $78^\circ<\theta_X<85^\circ$, and a split gives two edges within $3h$ of
$q\pm60^\circ$.}\label{tab:directions}
\end{table}

From the table, every notch has two slopes whose magnitudes differ by less than $57^\circ$, and every new
apex is above the left neighbour of its notch, since $\sin78^\circ>(1+e)\sin42^\circ$. A rhombus moves each
of its two chords by at most $8h$, because the defect $2\delta$ is the total signed change of geodesic
tangent around the cell and is at most $8h$; a split moves its two output directions from $q\pm\pi/3$ by
at most $3h$. So each move keeps the rough bounds $8^\circ<|\theta|<89^\circ$, and the improved bounds of
the table are then recovered from the invariant at the next front. This closes the induction in the proof of
Theorem~\ref{thm:finite}. In the first phase the down direction increases and the passing up direction
decreases at each rhombus, because $\theta\mapsto\theta\pm w(\theta)$ are increasing, so the initial value
$\Delta\le114^\circ$ is never exceeded.

\section{Error analysis of the certificates}\label{app:error}

This appendix states every numerical ingredient of the proof of Theorem~\ref{thm:break}. The detailed
estimates are in the supplementary notes \path{verify/notes/forcing.md} (rates $2/25$ and $1/20$, sections
\emph{Construction and replay} and \emph{Numerical certification}) and \path{verify/notes/drift.md} (rate $1/50$, Part~II, \emph{Numerical
bounds}), deposited with the programs. The programs are \path{cert.cpp} ($h=2/25$), \path{fast.cpp}
($h=1/20$) and \path{cert3.cpp} ($h=1/50$).

\subsection*{Normalisation} The top seed has depth $t=1$ (or $Y=0$ in \path{cert3.cpp}). The seed up chords
have scaled initial angle $q=\arctan(s\tan\beta)$ and log rise $I=2\arsinh((k/2)\sin q)$; the down chord has
magnitude $\arcsin((2/k)\sinh I)$, which gives vertical closure. All seed depths are below $1.18$, so the
three seed chords have total horizontal extent $\Lambda<1$.

\subsection*{Directions} \path{cert.cpp} stores each direction as an MPFR angle; \path{fast.cpp} and
\path{cert3.cpp} store a unit vector $(\cos,\sin)$ and renormalise it by the factor $(3-|z|^2)/2$, which
leaves the argument unchanged and turns a length error $d$ into $-3d^2/2-d^3/2$. The seed constants and the
fixed constants $C$, $S$, $\alpha$ have errors below $10^{20}\cdot2^{-p}$ at precision $p$. Each evaluation
of $E$, of $f$ or of a complex product, from inputs with given errors, has local error below
$10^{41}\cdot2^{-p}$, which is below the fresh allowance $B$ of Table~\ref{tab:cert}; the denominators are
bounded below by $1.9$ (for $E$ in angle form), $0.94$ (for $E$ in vector form), $1.99$ (for $f$ in vector
form, $C^2+1-S^2\cos H$) and $0.57$ (for $f$ in angle form, $C\tan(H/2)$ inside $\arctan$ in \path{cert.cpp},
where $H>\alpha$ and $\tan(\alpha/2)>0.575$; the reciprocal then amplifies an error at most by $3.1$), and all
intermediate magnitudes by $3$.

\subsection*{Propagation} Input errors are propagated by the entrywise Jacobian bounds of
Section~\ref{sec:break}, from $|E'-1|\le e^\ell-1$ and $|f'+1|\le C-1$; reflection and the two reflected
outputs of a triangle use one or two factors $e^\ell$ (at most $1.09$ and $1.19$ for $2/25$, $1.055$ and
$1.114$ for $1/20$, $1.022$ and $1.043$ for $1/50$). Every coefficient has slack above $10^{-4}$, which
absorbs the relative error below $10^{-14}$ of evaluating these positive sums in binary64. At $h=1/50$ the
multipliers are rescaled by exact division by $2^{100}$, with the exponent recorded; the largest unscaled
multiplier is below $2^{1710}$, so every angular error is below $2^{-190}$. The largest multipliers at the
other two rates are below $10^{88}$ and $10^{251}$.

\subsection*{Tests} Each rhombus angle $H$ is tested on the input directions before the update: as an angle
against $\alpha$ and $2\alpha$ in \path{cert.cpp}, and through $\cos H$ against $\cos\alpha$ and $\cos2\alpha$
with $\sin H>0.85$ in the other two. The margins in Table~\ref{tab:cert} exceed the propagated error by many
orders of magnitude. Output signs are asserted: up outputs have initial angle (in \path{cert.cpp}) or sine (in the
other two) above $0.12$, down outputs below $-0.15$, with positive horizontal components. The program flags a side when its ray is steeper than $1.04$ (angle,
\path{cert.cpp}) or has sine below $-0.86$ (the other two), and every triangle's left ray; this contains
every side flagged in the geometric sense $p\ge\alpha$ of Lemma~\ref{lem:forcing}, since $1.04<\alpha$ and
$0.86<\sin\alpha$. Shallow
rays are asserted below $1.039$ in angle or $0.859$ in sine, and a guard edge must be steeper than $1.039$ or
have sine below $-0.8599$; both thresholds have slack more than $0.004$ to $\alpha$. In the rectangle test the
binary64 values of $X$, $Y$, $x$, $y$ and $u$ have absolute errors below $10^{-9}$; the test asserts $X<0.6$,
$Y>0.8$ and $u>1.0001$ before these are relaxed to the hypotheses $X<0.61$, $Y_V>0.79$ of Lemma~\ref{lem:rect},
and the smallest four-corner slack is above $0.14$.

\subsection*{Depths and heights} At $h=2/25$ and $1/20$ depths are multiplied or divided by $D$ in binary64
with relative error below $10^{-12}$ per step; fewer than $10^7$ steps on any path give relative error below
$2\cdot10^{-5}$. At $h=1/50$ the program stores $Y$ and adds $\log D$, evaluated by a ten-term polynomial in
$D-1$ with $|D-1|<0.022$ (remainder below $10^{-18}$, rounding below $10^{-12}$ per step); with at most $10^9$
nodes and $|Y|<5000$, both asserted, the total error is below $0.01$, and $0.011$ covers printing. The
comparisons with the other parent and with a guard use local signs and the ratio $u$, not accumulated
depths. \path{check_cert.py} applies these tolerances before asserting the inversion and the cutoff.

\section*{Acknowledgements and use of AI}
Two AI systems were used under the author's direction, and their roles are recorded here by step.
Codex (OpenAI, model gpt-6.3-astra, high reasoning effort) proposed applying the classical conversion
between Euclidean and hyperbolic circles to this stacking rule (Lemma~\ref{lem:contact}), and originated the ordered-label
invariant and the proof of Theorem~\ref{thm:finite}, the desynchronisation mechanism, the forcing lemma
and the certificate programs behind Theorem~\ref{thm:break}, and the proof of Theorem~\ref{thm:fixed}, in
three proof rounds. Claude Opus 5.5 (Anthropic) checked each of these independently: it re-derived the
contact identity symbolically, re-derived the label updates and the invariant, checked every local
formula against direct Euclidean geometry, read the certificate programs and their error bounds,
replayed all six certificate runs with byte-identical output, wrote the independent Euclidean simulator
used for Figure~\ref{fig:spread} and for the check of Theorem~\ref{thm:fixed}, wrote the automated checkers
and their mutation tests, and drafted this paper. Codex then refereed the draft, and this version answers
that report.
The author directed the work and is responsible for its content.

\section*{Data and code availability}
The certificate programs, their outputs, the simulators and the verification scripts are deposited with
this paper at \href{https://doi.org/10.5281/zenodo.25139583}{doi:10.5281/zenodo.25139583} (identical to the folder \path{phyllotaxis-lattice} at tag \path{phyllotaxis-lattice-v1} of \url{https://github.com/jvvk/mathematics}), with a README giving the replay commands, their
working directories and SHA-256 checksums of the certificate outputs. The certification of
Theorem~\ref{thm:break} is computational (MPFR); no part of this paper is formalised in Lean.

\end{document}